%% file: recognition.tex
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[textwidth=6.05in,textheight=9in,centering,headheight=14pt,headsep=17pt,footskip=26pt]{geometry}
\usepackage{microtype,booktabs,enumitem,needspace}
\usepackage{xcolor}
\definecolor{links}{RGB}{19,62,123}
\usepackage[colorlinks,linkcolor=links,citecolor=links,urlcolor=links,
 pdfauthor={Michael Collier},pdftitle={What one long multiplication tensor determines},pdfsubject={Algebraic recognition of ordered multiplication},
 pdfkeywords={multiplication tensors, subrank, degeneration, finite-dimensional algebras}]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\setlist{itemsep=1pt,topsep=4pt,leftmargin=1.7em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\OO}{\mathcal O}
\newcommand{\End}{\operatorname{End}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\Span}{\operatorname{span}}

\newcommand{\id}{\mathrm{id}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\,$\,$#1}}

\newcommand{\para}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\kexact}{k_{\rm ex}}
\newcommand{\kval}{k_{\rm val}}
\newcommand{\affiliation}{Holaxis}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup\centering
    \medskip
    \normalsize\textbf{\authors}\par
    \small\textit{\affiliation}\par
    \smallskip\footnotesize December 30, 2026\par
  \endgroup}
\makeatother
\begin{document}
\title[Recognition from one long product]{What one long multiplication tensor determines}
\author{Michael Collier}
\address{\affiliation, Farmington, NY, USA}
\email{mike@holaxis.com}
\urladdr{https://orcid.org/0009-0005-8024-2206}
\date{}
\input{abstract}
\maketitle
\input{opening}
We call \eqref{eq:test} an \emph{exact restriction}. Put $\OO=F[[t]]$, $K=F((t))$ and use subscripts for extension of scalars. In a \emph{Laurent restriction} the maps are $K$-linear and the left side on each basis word has coefficients in $\OO$ with the displayed residue. Equivalently, this holds on integral inputs with their reductions on the right. The individual maps may have arbitrary poles.

\Needspace{5\baselineskip}
For $B=F^h$ with coordinatewise multiplication, the largest possible $h$ is the \emph{subrank} in the chosen model. In the exact case this is ordinary subrank. For \emph{geometric border subrank} $\underline{\mathrm Q}$, require the target tensor to lie in the Zariski closure of all outputs of the local maps over $\overline F$. We relate the two limiting tests in \cref{sec:stable}.

A \emph{full order} is a unital $\OO$-subalgebra $R\subset A_K$, finite over $\OO$, with $KR=A_K$. Its special fiber is $R/tR$. Quotients of $F$-algebras use surjective unital $F$-algebra homomorphisms.

\para{Why a short test can mislead}
For the target $F[b]/(b^3)$ and each $s\ge0$, there is a source
of dimension $s+3$ that passes an exact test at $s+1$ inputs but admits
no full order with a special fiber surjecting onto the target. The cubic
construction in \cref{sec:length} gives this example.
\Needspace{14\baselineskip}
\begin{theorem}[Recognition]\label{thm:rec}
Let $d=\dim A$, $b=\dim B$ and $s=d-b$. If $s<0$, neither test can succeed. Put $\mathrm{Cat}_n=\binom{2n}{n}/(n+1)$. For $s\ge0$ the following equivalences hold over every field.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{it:ex} Put $\kexact(s)=s+2$ for $s\le2$ and $\kexact(s)=1+\mathrm{Cat}_{s+2}-\mathrm{Cat}_{s+1}$ otherwise. At $k\ge\kexact(s)$, exact restriction is equivalent to a surjection $S\twoheadrightarrow B$ from a unital subalgebra $S\subseteq A$.
\item\label{it:val} At $k\ge\kval(s)$, Laurent restriction is equivalent to a surjection $R/tR\twoheadrightarrow B$ from the special fiber of a full order in $A_K$. Here $\kval(s)=1+H_{s+1}(s+1)$ with the interval counts of \eqref{eq:interval-bound}.
\end{enumerate}
Either witness yields restrictions in its own model at every positive length with one encoder and one decoder chosen before the length.
\end{theorem}

\para{From a witness to all lengths}
Given $S\twoheadrightarrow B$, take a linear section as encoder and extend the quotient map linearly to $A$ as decoder. For $R/tR\twoheadrightarrow B$, lift a basis of $B$ to $R$ and lift the readout on a free $\OO$-basis of $R$. Extend both maps over $K$. Multiplication in $R$ followed by reduction gives the required product in $B$ at every length.

Any successful test shortens by setting terminal inputs to $1$ and absorbing their images into $P$. At one input the composite has rank $b$, since in the Laurent case a nonzero minor in residue stays nonzero over $K$. This proves the dimension obstruction.

In fact one pair of \emph{Laurent polynomial} maps suffices at all lengths. In fixed ground-field bases truncate the lifted maps so far out that the encoder error sends $B_{\OO}$ into $tR$ and the decoder error sends $R$ into $tB_{\OO}$. This is possible since $R$ is a full lattice. The truncated encoder still lands in $R$ on integral inputs with the same reduction. All products stay there, so the precision required is independent of the word length.

\para{Passing from exact to Laurent}
For an exact witness $S$, the inverse image of $S$ under $A_{\OO}\to A$ is a full order whose special fiber surjects onto $S$. The reverse can fail. For the diagonal $S\subset F^2$, the order has basis $(1,1),(0,t)$ and special fiber $F[\epsilon]/(\epsilon^2)$. This cannot be an exact quotient of a subalgebra of $F^2$, by dimension and the nonzero nilpotent.

\para{Finding the witness}
The difficult direction of \cref{thm:rec} starts with unrelated encoders. In \cref{sec:exact} we compare the spaces spanned by suffix products on either side of an input. When the relevant ranks stop changing, the action at that input gives the quotient. In \cref{sec:laurent} we reserve the last argument and normalize the remaining encoders to sections of one decoder. Their differences take values in its $s$-dimensional kernel. This lets us find a common section on successive intervals. For that section, tests through length $s+1$ suffice to construct an invariant lattice. Restricting the action of its stabilizer gives the order.

Combining \cref{thm:rec} with the refinement in \cref{sec:exact} gives
\[
\begin{array}{c|rrrr}
  s&0&1&2&3\\ \hline
  \text{exact}&2&3&4&5\\
  \text{Laurent}&2&4&16&836
\end{array}
\]

The four exact entries are optimal. The Laurent entries are sufficient. For commutative sources the sharp uniform bound in both models is $s+2$ for every $s$ (\cref{thm:commsharp}).
\input{introend}
\input{exact}
\input{laurent}
\input{commutative}
\input{stable}
\input{socle}
\input{length}
\input{pair}
\input{quartic}
\input{classify}
\input{semisimple}

\section*{Verification and methodology}
The companion files map the 19 numbered results and six further groups of claims, including the abstract, to 189 declarations checked in Lean~4.19.0. The formal proofs sometimes take a different route from the arguments above. See \texttt{anc/README.md} for instructions to restore the sources and replay the proofs. Paths in the text are relative to the restored proof directory.

\para{AI assistance}
Under the author's direction, AI agents including OpenAI Codex developed conjectures and proofs, searched the literature, tested examples, wrote Lean code, and drafted and reviewed the manuscript. There has been no independent human mathematical review. Lean checks the formal statements. The correspondence between those statements and the text has been assessed by AI agents.

\para{License}
The manuscript and all files in this Hexagon version, including the Lean proofs and verification code, are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\Needspace{12\baselineskip}

\input{references}
\end{document}

%% file: abstract.tex
\begin{abstract}
Suppose a product in a finite-dimensional algebra $A$ simulates a product in $B$ using a separate linear encoder at each input. Over any field, one sufficiently long test forces a single encoder and decoder to work at every length in the same model. A sufficient length depends only on $s=\dim A-\dim B$. Exact simulation is characterized by a quotient of a unital subalgebra, and Laurent simulation by a quotient of the special fiber of an order. For commutative sources the sharp uniform threshold is $s+2$ in both models.

For the fixed target $F[x]/(x^4)$, exact recognition has a polynomial upper bound in $s$, while Laurent recognition requires exponentially many inputs in the worst case. For an explicit family of sources, a target with radical $I$ passes at six inputs on some member precisely when its semisimple quotient is $F$, $I^4=0$ and $\dim I^3\le1$. Six is optimal in both models. Among these targets, a nonzero cube polynomial on $I$ gives linear growth of the last exact length and exponential growth of the last Laurent length. If it vanishes, every sufficiently large member admits one exact pair for all lengths.

For semisimple targets over an algebraically closed field, geometric degeneration at a quasipolynomial length forces exact simulation at every length. Over any field, tests against direct powers of simple algebras determine the entire semisimple quotient. Over a fixed algebraically closed field, a polynomial bound for geometric recognition of all semisimple targets is equivalent to polynomial stabilization of the border subrank of iterated matrix multiplication.
\end{abstract}

%% file: opening.tex
\section{The recognition problem}\label{sec:intro}

Can one long product stand in for a multiplication table? Consider two algebras $A$ and $B$, and suppose that a device multiplies elements of $A$. To use it for $B$, we may encode each argument separately and decode only the final answer. At $k\ge1$ inputs the question is whether there are linear maps $X_i\colon B\to A$ and $P\colon A\to B$ with
\begin{equation}\label{eq:test}
 P\bigl(X_1(b_1)\cdots X_k(b_k)\bigr)=b_1\cdots b_k
 \qquad (b_i\in B).
\end{equation}
The encoders need not agree or preserve the unit. They need not respect any shorter product.

We prove that a sufficiently long test makes this freedom unnecessary. One can choose an encoder and a decoder, once and for all, which work in the same model at every positive length. The key parameter is the number of dimensions available in $A$ beyond those needed to decode $B$. But the meaning of a successful test matters. Even for a four-dimensional target, allowing poles and taking a limit can prolong the appearance of success exponentially.

Throughout, algebras are nonzero, finite-dimensional, associative and unital over a field $F$ unless otherwise specified. Write $T_k(A)$ for the multilinear map $(a_1,\ldots,a_k)\mapsto a_1\cdots a_k$. The length $k$ counts inputs. The tensor has $k+1$ factors including the output.

\subsection{Two ways to test a product}

%% file: introend.tex
\subsection{How long can a test mislead?}

Take $B=F[b]/(b^4)$. In \cref{sec:length} we exhibit a $22$-dimensional $A$ for which the last exact test succeeds at nine inputs. The last successful Laurent test has between 18 and 39 inputs. This example belongs to a family where the first endpoint grows linearly and the second at least exponentially in the dimension gap. The distinction persists when we take the worst case over all sources of bounded dimension. A degree-fourteen polynomial suffices for exact recognition of $B$ over every field, whereas the least sufficient Laurent length grows exponentially. We also characterize all fixed targets exhibiting this separation on the same family. Success at six inputs on some member of the family detects eligibility. Five inputs can give a false positive in both models. For eligible targets the cube polynomial on the radical decides between separation and uniform simulation.

If $B$ is semisimple and $F$ is algebraically closed, there is a stronger conclusion. Even a geometric degeneration at one length $\exp(O(\log^2(s+2)))$ gives an exact pair of maps. Neither the number of simple factors of $B$ nor their sizes enters this estimate. The argument matches large matrix blocks and reduces the remaining problem to the simultaneous reading of labels along chains of lattices.

\subsection{Stable subrank and related work}

The simplest semisimple target is $F^h$. Its product performs $h$ independent scalar multiplications in parallel. Chang, Gesmundo and Zuiddam~\cite[Proposition~2.7 and the discussion following it]{CGZ} left open how the eventual border subrank of long multiplication is related to invariants of the algebra. Cui~\cite[Theorems~1.1 and 1.2]{CuiIterated} gives the stable scalar value for exact subrank over any field and border subrank over $\mathbb C$, with explicit lengths. Writing $J(A)$ for the Jacobson radical, over an algebraically closed field we obtain
\begin{equation}\label{eq:value}
 A/J(A)\simeq\prod_i M_{n_i}(F)
 \quad\Longrightarrow\quad
 \lim_{k\to\infty}\underline{\mathrm Q}(T_k(A))=\sum_i n_i .
\end{equation}
Here the number of tensor factors grows. Taking tensor powers at fixed order defines a different asymptotic invariant.

Our criterion for arbitrary semisimple targets recovers this formula and identifies the original-field Laurent value. Matrix tests recover the individual widths, and tests with powers of simple algebras recover the entire semisimple quotient. We also give commutative local examples of socle degree $r$ with first stabilization lengths $r+1$ and $2r+1$. This rules out a uniform additive shift of $r$ even within the commutative local class~\cite[discussion after Proposition~3.1]{CGZ}.

For two inputs in equal dimension, exact recognition is Albert's theorem on isotopy of unital associative algebras~\cite{Albert}. For a split source $F^d$, the exact bound $s+2$ also follows from the multilinear Alder--Strassen bound~\cite[Theorem~19]{BMS}.

Bl\"aser and Lysikov~\cite[Theorem~3.2]{BL} compare equal-dimensional unital algebra and tensor degenerations over algebraically closed fields. Over $\mathbb C$, Chang, Gesmundo and Zuiddam~\cite[Theorem~2.6]{CGZ} show that degeneration passes to shorter products and, in equal dimension starting at two inputs, to longer ones. Our recognition criterion allows unequal dimensions and retains the original field in both the exact and Laurent models.

%% file: exact.tex
\section{Exact products}\label{sec:exact}
We recover a common action from a single site by comparing suffix spaces. The quotient construction below works over any commutative base ring. For a related syntactic quotient see~\cite[Theorem~3.14 and Example~3.15(4),(6)]{AMU}. Let $g\colon U\to B$ be linear on a submodule $U\subseteq A$ with $g(u)=1$ for some $u\in U$. In the stabilizer $T=\{a\in A:aU\subseteq U\}$ take
\[
 R=\{a\in T:g(ax)=v g(x)\ \text{for some }v\in B\text{ and all }x\in U\}.
\]
Evaluation at $u$ gives $v=q(a):=g(au)$. Linearity and composition make $R$ a unital subalgebra and $q$ a homomorphism, onto if every $v$ occurs. For right actions pass to opposite algebras.

Reserve the last input as a free argument. For $0\le i\le j<k$ put
\[
 a_{ij}=X_{i+1}(1)\cdots X_j(1),\qquad a_{ii}=1,\qquad f_i(z)=P(a_{0i}z).
\]
Let $D_i$ span all products $X_{i+1}(v_{i+1})\cdots X_k(v_k)$. By \eqref{eq:test}, $f_i(D_i)=B$ and
\[
 X_m(v)D_m\subseteq D_{m-1},\qquad
 f_{m-1}(X_m(v)z)=v f_m(z)\quad(z\in D_m,\ 1\le m<k).
\]
For $(i,j]$ record the dimensions
\[
 x_{ij}=d-\dim a_{ij}A,\qquad
 q_{ij}=\dim(a_{ij}A/a_{ij}D_j).
\]
Thus $x_{ij}+q_{ij}\le s$, since $f_i(a_{ij}D_j)=B$.
Enlarging the interval cannot decrease $x_{ij}$ by the rank inequality for products.

\begin{lemma}[Equal ranks]\label[lemma]{lem:anchors}
If $0\le i<m\le h<k$ and
\[
 x_{i,m-1}=x_{ih},\qquad q_{i,m-1}\ge q_{mh},
\]
then $B$ is a quotient of a unital subalgebra of $A$.
\end{lemma}
\begin{proof}
Set $a=a_{i,m-1}$, $c=a_{mh}$ and $w=X_m(1)$.
Equal ranks give $awcA=aA$, so choose $r$ with $awcr=a$.
Left multiplication by $aw$ induces a surjection
\[
             cA/cD_h\longrightarrow aA/aD_{m-1}
\]
since $wcD_h\subseteq D_{m-1}$. The inequality on $q$ makes it injective.
Thus for $u\in D_{m-1}$ we have $cru\in cD_h\subseteq D_m$, since its
image is the class of $au$. Hence $X_m(v)cr$ preserves $D_{m-1}$ and
\[
 f_{m-1}(X_m(v)cru)=v f_m(cru)=v f_i(awcru)=v f_{m-1}(u).
\]
This gives the required action.
\end{proof}

\begin{proof}[Proof of \cref{thm:rec}\,\textup{(i)}]
Suppose there is no such quotient.

\para{An interval bound}
For integers $0\le x\le y\le s$ we claim
\[
 \left.\begin{aligned}
 x_{ij}&\le x\\
 q_{ih}&\ge s-y\quad(i\le h\le j)
 \end{aligned}\right\}
 \quad\Longrightarrow\quad
 j-i+2\le N(x,y):=\binom{x+y+3}{x+1}-\binom{x+y+3}{x}.
\]
Once $x_{ip}=x$ for some $p<j$, we have $x_{ih}=x$ for all $p<h\le j$.
At $m=p+1$, \cref{lem:anchors} forces $q_{mh}>q_{ip}\ge s-y$
throughout that range. If $y=0$ this excludes $p<j$. Hence on $(m,j]$ we can lower $y$ by one
and cap $x$ at $y-1$ since $x_{mj}+q_{mj}\le s$.

Induct on $x+y$. For $x=0$ removing the first site repeatedly gives
$j-i\le y=N(0,y)-2$. For $x>0$ put $z=\min(x,y-1)$. Pascal's identity
and symmetry give
\[
 N(x,y)=N(x-1,y)+N(z,y-1).
\]
Put $p=i+N(x-1,y)-1$. If $p\ge j$ we are done since $N(z,y-1)\ge2$.
Otherwise $x_{ip}=x$, for the bound with $x-1$ would give
$p-i+2\le N(x-1,y)$. The cut at $p+1$ now gives
$j-p+1\le N(z,y-1)$ by induction. Adding $p-i+1=N(x-1,y)$ proves the claim.

\para{Growth in a right ideal}
Let $U,V$ be the prefix spans just before and after an input $H$ other
than the first. Freeze the remaining inputs at $1$ to obtain readouts
$f,g$ on $U,V$ respectively. Then $f(U)=B$, $UH(c)\subseteq V$ and
$g(uH(c))=f(u)c$.
If $U$ lies in a right ideal $I$ with $IH(1)=I$, then $\dim V>\dim U$.
Indeed right multiplication by $H(1)$ is invertible on $I$, with inverse
right multiplication by some $r\in A$ by Cayley--Hamilton.
Thus $\dim V\ge\dim U$. Equality gives $UH(1)=V$, so $UH(c)r\subseteq U$
and $f(uH(c)r)=g(uH(c))=f(u)c$, the forbidden action.

\para{The last two letters}
For a binary test $P(Z(u)Y(v))=uv$, any right ideal $I$ containing
$Z(B)$ has dimension greater than $b$. Indeed $P(Z(u)Y(1))=u$, so
$\dim Z(B)=b$. At equality $Z(B)=I$. Right multiplication by $Y(1)$ is then injective
on $I$, so $IY(1)=I$, contradicting strict growth inside $I$. By reversal the same bound holds for any left ideal
containing $Y(B)$.

For $k\ge2$ take $a=a_{0,k-2}$, $U=aA$, $Z(u)=aX_{k-1}(u)$ and $Y=X_k$.
Thus $\dim U>b$, excluding $k\ge2$ when $s=0$.
For $s\ge1$ we have $x_{0,k-2}=d-\dim U\le s-1$. The interval bound
on $(0,k-2]$ with $(x,y)=(s-1,s)$ gives
\[
 k\le N(s-1,s)=N(s,s)-N(s-1,s-1)
   =\mathrm{Cat}_{s+2}-\mathrm{Cat}_{s+1}.
\]

\para{One or two spare dimensions}
By shortening take $k=s+2$ with $s=1$ or $2$.
Write $X,Y$ for the first two encoders and $x,y$ for their unit images.
The right ideals $xA,yA$ have codimension at most one.
For $s=2$ this follows from $\dim xyA>b$ and the rank inequality for products.
For $s=1$ the last two letters give $xA=A$, while varying the last
input gives $\dim yA\ge b$.
These ideals are two-sided since a right ideal of codimension one is
the kernel of the action on its one-dimensional quotient.

We claim $y$ is invertible. Otherwise put $I=yA$, of dimension $b+s-1$.
For $s=1$ the binary test with $X$ and $yX_3$ forces $\dim I>b$, impossible.
For $s=2$ denote the last two encoders by $Z,W$
and their unit images by $z,w$. Reversing the codimension argument gives the two-sided ideal $Az$.
Freeze $Y$ and one of $Z,W$ at the unit. The remaining suffixes
\[
             yzW(c)\in Iz,\qquad yZ(c)w\in Iw
\]
lie in the indicated left ideals, since $zA\subseteq Az$.
The binary tests with $X$ free force both dimensions above $b$.
Since $Iz,Iw\subseteq I$ and $\dim I=b+1$, we get $Iz=Iw=I$.

Now freeze only $Y$. Starting with $X(B)y\subseteq I$ of dimension $b$,
adjoining $Z$ and then $W$ on the right gives two strict increases
inside $I$, a contradiction. Thus $y$ is invertible.

By reversal all $s$ middle unit images are invertible.
\Cref{lem:anchors} now gives $s$ strict increases in suffix dimension
from $D_{k-1}$ to $D_1$, so $D_1=A$. Thus $P(X(c)u)=cP(xu)$ for all $u\in A$.
The linear span $X(B)A$ is principal, say $eA$, since it contains
$xA$ of codimension at most one. Take $e=x$ or $1$. Since $X(B)A=eA$, we can choose $r_i$ and then $R_c$ satisfying
\[
   e=\sum_i X(a_i)r_i,\qquad eR_c=\sum_i X(ca_i)r_i.
\]
Then $g(u)=P(eu)$ maps $A$ onto $B$ since $x\in eA$, and
$g(R_cu)=\sum_i ca_iP(xr_i u)=c g(u)$, again a contradiction.
\end{proof}

\para{A sharp linear threshold}
Suppose each principal right ideal of $A$ is two-sided.
Then $s+2$ inputs suffice for every target.
Reserve the first input and start with a prefactor $a=1$.
If a later unit image $v$ satisfies $avA\subsetneq aA$, freeze its letter
at $1$ and move $v$ left, replacing each preceding encoder $X$ by $X'$
with $vX'(b)=X(b)v$. These equations are solvable by hypothesis, and we
can choose the solutions linearly on a basis. Replace $a$ by $av$.
Each deletion lowers $\dim aA$ by at least one and leaves the first input free.

When the process stops with $l$ inputs, each unit image $v$ after the first
satisfies $avr=a$ for some $r$.
Since $(vr-1)A$ is two-sided, $aA(vr-1)\subseteq a(vr-1)A=0$.
Thus right multiplication by $v$ on $aA$ has inverse right multiplication by $r$.
In the absence of a quotient the prefix spans in $aA$, including the
prefactor, start in dimension $b$ and grow strictly at every subsequent
input. Hence $b+l-1\le\dim aA\le d-(k-l)$, proving $k\le s+1$.

The hypothesis includes commutative and reduced algebras.
In the reduced case a zero product remains zero in reverse order since
the reverse product squares to zero. Thus $a^2x=0$ implies $axa=0$,
so $(ax)^2=0$ and $ax=0$. Left multiplication by $a$ is invertible
on $aA$, giving $a^2r=a$ for some $r$. Reversing $a(1-ar)=0$
gives $ara=a$. The idempotent $ar$ is central since the off-diagonal
corners square to zero, so $aA=arA$ is two-sided.

For $B=F[\epsilon]/(\epsilon^2)$ this bound holds for every source.
A nonreduced source already contains a copy of $B$ generated by a nonzero
square-zero element. The bound is sharp for every $s$ over every field.
At $k=s+1$, use $A=F^{k+1}$. At site $i$ encode $x+y\epsilon$ by
putting $y$ in coordinate $i$ and $x$ in every other coordinate.
The zeroth product coordinate is the scalar term, and summing the others
gives the coefficient of $\epsilon$. Yet a lift $z$ of $\epsilon$ under
a subalgebra quotient would satisfy $z\prod_{j:z_j\ne0}(1-z_j^{-1}z)=0$,
whose image is $\epsilon$.

\para{Improved exact lengths}
Two computer-assisted refinements are useful. For $s=3$ five inputs
suffice over every field. This makes $s+2$ optimal through gap three
by the dual number example. In general one may replace $\kexact(s)$ by
\[
 \min\{\kexact(s),\,3+2s+32D(s+11)\},\qquad
 D(n+4)=D(n+3)+D(n),\quad D(0)=\cdots=D(3)=1 .
\]
Thus $O(1.3803^s)$ inputs suffice, since $1.3803^4>1.3803^3+1$.
The five-input argument reduces the remaining case to a corner of
codimension three. Associativity then determines the missing scalar
entry of a multiplicative lift. The general argument counts runs of
constant prefix and suffix dimensions, weighting the two directions
of a rank change differently. The full proofs are the Lean theorems
\texttt{five\_criterion} and \texttt{pure\_exact}. The accompanying
guide \texttt{exact-bounds.md} describes the two reductions.

%% file: laurent.tex
\section{Laurent products}\label{sec:laurent}
We reserve the last input as a free argument. On the preceding inputs we first find a common encoder for products through length $s+1$. We then replace its left multiplications by operators preserving a common lattice.

\subsection{Normalization and ordered selection}
Choose a basis of $B$ beginning with $1$. Adding $t^N1_A$ to each $X_i(1)$ preserves all basis-word residues for $N$ sufficiently large, by continuity. We can also make every $X_i(1)$ invertible since the determinant of left multiplication by $X_i(1)+z1_A$ is monic in $z$. Put $g_0=1$ and $g_i=X_1(1)\cdots X_i(1)$ after this change. The replacements
\[
   X_i(x)\longmapsto g_{i-1}X_i(x)g_i^{-1},\qquad P(z)\longmapsto P(zg_k)
\]
make every unit image $1_A$ and preserve the decoded product by cancellation.

The marginals $M_i=PX_i$ now reduce to the identity and satisfy $M_i(1)=P(1)$. Replace $P$ by $M_1^{-1}P$ and $X_i$ by $X_iM_i^{-1}M_1$. These changes of coordinates reduce to the identity and give
\[
       PX_i=\id,\qquad X_i(1)=1,\qquad \dim_K\ker P=s .
\]
All ordered subwords still pass their tests by unit insertion.

For a set $I$ of positions let $\mathcal H(I)$ be the sections of $P$ of the form
\[
             X=\sum_{i\in I}X_i T_i,\qquad
             T_i\in\End_{\OO}(B_{\OO}),\qquad \sum_{i\in I}T_i=\id.
\]
Write $[I]$ for the $\OO$-span of the columns of the $X_i$ with $i\in I$. A section belongs to the hull $\mathcal H(I)$ exactly when its columns lie in $[I]$. Indeed, applying $P$ forces the coefficient matrices to sum to the identity. In particular the hull of sections drawn from several hulls lies in the hull of the union.

A section common to $j$ successive intervals works as a repeated encoder through length $j$, even if it does not preserve $1$. Expand one factor per interval and apply the ordered subword tests. In each argument the integral coefficients sum to the identity. The same expansion allows a further input at any reserved position after the intervals.

For $p\ge1$ put $u=\max(1,\lfloor p/2\rfloor)$ and $v=\lceil p/2\rceil$.
Let $c_i=\binom{p+1}{i}$ for $1\le i\le p$, put
$C_j=\sum_{i=1}^j c_i$ for $0\le j\le p$ and let
$\rho(a)=\max\{C_j:C_j\le a\}$. Define
\[
 N(0,a)=0,\qquad N(w+1,a)=\sum_{b=0}^a\big(1+N(w,\rho(b))\big),
 \qquad B_p(w)=N(w,C_p).
\]
The interval counts in \cref{thm:rec} are given by
\begin{equation}\label{eq:interval-bound}
\begin{split}
 H_1(p)&=1,\qquad H_2(p)=p+1,\qquad H_3(p)=2^{p+1}-1,\\
 H_4(p)&=1+B_p(u)+B_p(v),\\
 H_{j+1}(p)&=\binom{H_j(p)+u}{u}+\binom{H_j(p)+v}{v}-1\qquad(j\ge4).
\end{split}
\end{equation}
\begin{lemma}[Successive intervals]\label[lemma]{lem:hulls}
For any sequence of sections of the same $P$ with $\dim_K\ker P\le s$, length $H_j(s+1)$ suffices for $j$ successive disjoint nonempty intervals whose hulls meet.
\end{lemma}
\begin{proof}
Set $p=s+1$. Let $V_{l,r}$ be the $\OO$-column span on $[l,r]$, zero when empty. For two spans put
\[
  d(S,A)=\dim_F S/((S\cap A)+tS).
\]
This is the minimum number of generators of $(S+A)/A$ by Nakayama.
It cannot increase on shrinking $S$ or enlarging $A$.
Indeed a submodule of a $q$-generated module over $\OO$ needs at most
$q$ generators, by lifting it to a submodule of $\OO^q$. Adjoining to $A$ a vector of $S$
outside $A+tS$ decreases $d(S,A)$ strictly.

One interval is immediate. For $n$ sections take a basis of the module
generated by all columns of $X_{i+1}-X_i$ from among these columns,
by Nakayama. Its size is $m\le s$ since the columns lie in $\ker P$.
At any gap $i$ missed by the basis write $X_{i+1}-X_i=U+V$ using
earlier basis columns for $U$ and later ones for $V$. Then $X_i+U=X_{i+1}-V$
belongs to both hulls across this gap. This proves the two-interval bound.

We use the following count twice. In a full binary tree suppose the
path to each internal node takes fewer than $h$ left turns and fewer
than $w$ right turns. There are at most $\binom{h+w}w$ leaves.
Indeed pad each leaf address to $h$ left and $w$ right turns in any
order. The results are distinct since no address extends another.

\para{Three intervals}
Assume no three successive hulls meet. For $x<z$ put
$A=V_{1,x}$, $S=V_{x+1,z-1}$, $B=V_{z,n}$ and
$a=d(S,A)$, $b=d(S,B)$. Split $[x,z]$
recursively down to singletons, always cutting after the largest $q\in[x,z-1]$
such that all middle columns through $q$ lie in $A+tS$.
In the right piece $[q+1,z]$, unless a singleton, some
column of $X_{q+1}$ lies outside $A+tS$, so $a$ drops.

In the left piece $[x,q]$, unless a singleton, $b$ drops too.
Indeed some middle column from $q$ onwards must lie outside $B+tS$.
Otherwise put $U=A\cap S$ and $V=B\cap S$. All middle columns
lie in $U+tS$ or $V+tS$, so Nakayama gives $S=U+V$.
Each column of $X_q$ then has expressions $u+tv=v'+tu'$
with $u,u'\in U$ and $v,v'\in V$. Subtracting $t(u'+v)$
moves it into $U\cap V$. The new matrix still decodes to the
identity modulo $t$, so right multiplication by the inverse of
its decoded matrix gives a common section, a contradiction.

Neither count can increase. Thus each internal node is reached
in at most $b$ left and $a$ right turns, using the initial counts.
Since positions are leaves, $z-x+1\le\binom{a+b+2}{a+1}$.

List the basis gaps as $k_1\le\cdots\le k_m$, with repetitions,
and put $k_0=0$, $k_{m+1}=n$. Take $x=k_i+1$, $z=k_{i+1}$.
The prefix and suffix contain the first $i$ and last $m-i$ basis
vectors respectively, so telescoping gives $a\le m-i$, $b\le i$.
Hence, also when $x\ge z$ by inspection,
\[
  k_{i+1}-k_i\le\binom{m+2}{i+1},\qquad n\le 2^{m+2}-2.
\]

\para{Further intervals}
Suppose $j\ge3$, let $H=H_j(s+1)$ and assume no $j+1$ successive
intervals have a common section. If $m=0$ all sections coincide and
$n\le j$. Otherwise cut at gap $k_{\lceil m/2\rceil}$.
On each side order the list outwards from the cut, reversing the
whole list when treating the left side.

Build a binary tree on that side. In $[l,r]$ put $A=V_{1,l}$,
including the opposite side. Take as node the largest $k$ for which $A$ and
$V_{k,r}$ contain a common section, which exists since $l$ qualifies.
Recurse on $[l,k-1]$ and $[k+1,r]$.

On a path ending at a nonempty interval, record one such section at every left turn.
All recorded sections belong to the final prefix and lie in
successive discarded suffixes in reverse order. Hence $H$ left turns
would give $j$ intervals by induction on the recorded sections,
grouping their suffixes and filling gaps, plus the final prefix.

The count $d(V_{l,r},A)$ never increases along a path. On a right turn
put $C=V_{k+1,r}$. Some column of $X_{k+1}$ lies outside $A+tC$.
Otherwise subtract columns in $tC$ and invert the decoded matrix as
above to obtain a common section in $A$ and $C$, contrary to maximality.
Since $d(C,A)\le d(V_{l,r},A)$, adjoining $X_{k+1}$ to the prefix strictly decreases $d(C,A)$,
so the count drops on each right turn.
At the root the prefix contains the median basis vector and all those
on the opposite side. Telescoping gives initial counts at most
$\lceil m/2\rceil-1\le u-1$ on the left and
$\lfloor m/2\rfloor\le v-1$ on the right.

Now each position has an address with fewer than $H$ left turns
and fewer than $w$ right turns, where $w=u$ or $v$.
The empty subintervals are leaves, so the number of positions is the
number of internal nodes, at most $\binom{H+w}w-1$. Adding the two sides
proves the last line of \eqref{eq:interval-bound} for $j\ge4$.

\para{Four intervals}
For $j=3$ list the recorded sections in left-turn order and choose
basis gaps for this new list. No three successive intervals have
a common section, even in reverse order. Lay out $p$ blocks of $c_1,\ldots,c_p$
places. The three-interval estimate puts the records between successive
basis gaps in successive blocks, leaving unused places if necessary.
Indeed the new basis has size at most $s$, and repeated gaps give empty groups.

At a right turn the earlier records lie in the prefix hull and the
later records in the right child hull. These hulls are disjoint by
maximality of $k$. Thus every internal split of the records at a right
turn is a basis gap by the omitted-gap argument. No block is shared
by two positive runs of left turns.

Keep the records in path order. After a run ends in block $i$, the
later blocks have capacity $C_p-C_i=C_{p-i}$ by symmetry.
A left turn consumes one place. A right turn discards the rest of a
partly used block, rounding the remaining allowance down to $\rho(a)$.
This leaves the greatest possible allowance after each run, by
induction. Indeed any block boundary $x\le a$ satisfies $x\le\rho(a)$,
and $\rho$ is nondecreasing. Starting with $a$ places and fewer than
$w+1$ right turns, choose the initial left run leaving $b$ places.
The address either stops or continues after one right turn with
$\rho(b)$ places and fewer than $w$ further right turns. This gives
the recursion for $N$ and bounds the required length by
$1+B_p(u)+B_p(v)$. In particular $H_4(4)=835$ and $H_4(5)=24069$.
\end{proof}

\subsection{A finite test for bounded products}
For a word $w$ use subscripts for products in word order, with the identity for the empty word. For a family of maps write $DU=\sum_i D_iU$.

\begin{lemma}[Two lattices]\label[lemma]{lem:twolattices}
Let $D_0=I,D_1,\ldots,D_a$ be $h$-square matrices over $K$, $h>0$. For a full lattice $N_0$ put $N_j=\sum_{|w|\le j}D_wN_0$. There are full lattices $L,M$ with
\[
 N_0\subseteq M,\qquad L\subseteq N_{h-1},\qquad D_iL\subseteq M
\]
such that the reductions $\overline D_i:L/tL\to M/tM$ satisfy $\dim\overline D U\ge\dim U$ for every subspace $U$.
\end{lemma}
\begin{proof}
Subject to $N_0\subseteq M$ and $D_iL\subseteq M$, minimize first $\dim_F M/L$, then $\dim_F M/N_0$. The identity ensures $L\subseteq M$. If some $U$ shrinks in reduction, enlarge $L,M$ by adjoining lifts of bases of $U,\overline D U$, respectively, divided by $t$. This preserves the inclusions and decreases the first minimum.

The generator count of \cref{lem:hulls} also controls the distance
from $N_0$. Put $H[j]=tH+(H\cap N_j)$, so $d(H,N_j)=\dim_F H/H[j]$.
The pair $L[j],M[j+1]$ is admissible. Comparing the first dimensions gives
\[
 d(M,N_{j+1})\le d(L,N_j)\le d(M,N_j).
\]
Equality on the left forces $M[j+1]=M$ by the second minimum.
Thus the count decreases strictly until zero.
Since $N_0\not\subseteq tM$ (otherwise take $tL,tM$), $d(M,N_0)\le h-1$. Hence $M\subseteq N_{h-1}$.
\end{proof}

\begin{lemma}[Finite moments]\label[lemma]{lem:finite}
Suppose $PQ=I_b$, $\dim\ker P=h$, and finitely many $R_i\in M_{b+h}(K)$ and $C_i\in M_b(F)$ satisfy
\[
                 PR_wQ\equiv C_w\pmod t \qquad(|w|\le h+1).
\]
There are matrices $S_i$, each a $K$-linear combination of nonempty words in the $R_i$, preserving a full lattice $\Lambda$ containing $Q\OO^b$ with $P\Lambda=\OO^b$ and $PS_i\equiv C_iP$ on $\Lambda$. In particular $PS_wQ\equiv C_w\pmod t$ for every word. Testing only through length $h$ does not suffice in general.
\end{lemma}
\begin{proof}
Use $Q$ to write $K^{b+h}=K^b\oplus K^h$ with $P$ first projection.
Set $G=\OO^b\oplus K^h$, $N_0=\OO^b\oplus t^N\OO^h$ and
$N_j=\sum_{|w|\le j}R_wN_0$. Choose $N$ large enough that
$PR_w$ sends the second summand of $N_0$ into $t\OO^b$ for
$|w|\le h+1$. The tests give $N_{h+1}\subseteq G$ and
$PR_i\equiv C_iP$ on $N_h$.

Minimize the same two dimensions as in \cref{lem:twolattices}, now under
\[
  N_0\subseteq L\subseteq M\subseteq G,\qquad R_iL\subseteq M .
\]
The pair $N_0,N_1$ qualifies. The same truncations are admissible,
and $d(M,N_0)\le h$ since the first $b$ basis vectors remain
independent modulo $tM$ by projection. Thus $M\subseteq N_h$.

Reduce $I,R_i$ as maps $L/tL\to M/tM$. On the kernels of the
reduced projections to $F^b$ they still satisfy the dimension inequality
of \cref{lem:twolattices}. Indeed $PR_i\equiv C_iP$ on $L$, so lifts
of a subspace in the kernel and of its joint image have first coordinates
in $t\OO^b$. Dividing these lifts by $t$ in the enlargement argument
therefore stays inside $G$.

Let $W$ be the $K$-span of nonempty words in the $R_i$. Left multiplication by each $R_i$ preserves $W$.
Evaluate operators on a basis of $L$ to regard them as tuples of
$n=b+h$ columns. For $H=L,M$ reduce $W\cap H^n$ in $(H/tH)^n$,
obtaining spaces $X,Y$ respectively. Both have dimension $\dim_K W$
since the intersections span $W$ and are saturated in $H^n$.
Project each column by $P$. The identity gives inclusion of the image
of $X$ in that of $Y$. The kernel in $X$ has dimension at most that
in $Y$. Filter each kernel by requiring the first $r$ columns to vanish.
Column $r+1$ identifies each successive quotient with a subspace of
the corresponding one-column kernel. The reduced $I,R_i$ carry
the first subspace into the second by left multiplication, since
$PR_i\equiv C_iP$ on $L$. Apply the dimension inequality to each
pair and sum. Thus the images coincide.

Each $R_i$ represents a point of $Y$. Lift its projected columns from
$X$ to $S_i\in W$ preserving $\Lambda=L$. Then
$PS_i\equiv PR_i\equiv C_iP$ on $\Lambda$, and iteration gives every moment.

For sharpness take one letter $R$ shifting $e_0,\ldots,e_h$ forward and killing $e_h$. Let $Q(1)=e_0$, $P(e_j)=1$ and $C=1$. Then $PR^jQ=1$ for $0\le j\le h$. Every combination of nonempty words in $R$ has $(h+1)$st power zero, so even changing the section would not suffice.
\end{proof}

\subsection{The order of the visible action}
\begin{proof}[Proof of \cref{thm:rec}\,\textup{(ii)}]
Reserve $Q=X_k$. Apply \cref{lem:hulls} to the preceding positions with $j=s+1$ to obtain $X$. For a basis $(b_i)$ of $B$ let $R_i$ be left multiplication by $X(b_i)$ on $A_K$ and $C_i$ left multiplication by $b_i$ on $B$. The reserved position supplies the argument of each operator, so the hypotheses of \cref{lem:finite} hold with $h=s$.

View $B$ as an $\OO$-algebra by reduction. Apply the construction of \cref{sec:exact} with $U=\Lambda$, $u=Q(1_B)$ and $g$ the reduction of $P$. Each $S_i$ is left multiplication by some $z_i\in A_K$, so $g(z_ix)=b_i g(x)$ on $\Lambda$. Thus $z_i\in R$ and $q(z_i)=b_i$, giving surjectivity.

Since $Q(1_B)=1_A$, we have $1_A\in\Lambda$ and hence $T\subseteq\Lambda$.
Clear denominators on products of lattice generators to get
$t^m\Lambda\Lambda\subseteq\Lambda$ for some $m\ge0$. Thus
\[
 t^{m+1}\Lambda\subseteq tT\subseteq R\subseteq T\subseteq\Lambda ,
\]
where $tT$ acts by zero through $g$. Hence $R$ is a full order
and $q$ factors through $R/tR$.
\end{proof}

%% file: commutative.tex
\subsection{Commutative sources}

\begin{theorem}[Sharp recognition and reuse]\label{thm:commsharp}
If $A$ is commutative and $s=\dim A-\dim B\ge0$, then $k\ge s+2$
suffices in both parts of \cref{thm:rec}. Moreover, in any such Laurent
test with $X_i(1)=1$, there are at least $k-s$ positions whose given
encoders work together with a common decoder at every length, in any
order and with repetitions.
Both bounds are sharp over every field.
\end{theorem}

\begin{proof}
The exact bound follows from \cref{sec:exact}. In the Laurent case
we use all $k$ positions, including the last. Normalization and \cref{lem:hulls} with $H_2(s+1)=s+2$ give a common
encoder for two inputs. Symmetry forces $B$ to be commutative.
For the reuse assertion return to the given test with $X_i(1)=1$. We can use distinct sites in any
order by filling omitted positions with units.

Put $E=\overline F$, $O=E[[t]]$, $L=E((t))$ and start with $f=1$.
Each local factor of $A_E$ has residue field $E$, hence has residue
field $L$ after base change. If a remaining basis letter $X_i(c)$ has
residue-field image $\lambda$ of negative valuation in a factor where
$fA_L$ is nonzero, fix
input $i$ at $1-\lambda^{-1}c$ and multiply $f$ by its encoding.
The input reduces to $1$ and the multiplier is nilpotent on that factor,
so $D=\dim_L fA_L$ drops. After $r$ deletions, $D\ge b=\dim B$
as long as one site remains, since $P(fX_i(-))$ reduces to the identity.
Thus $k-r\ge D-b+2\ge2$ throughout. At termination the remaining
letters act on $fA_L$ by commuting integral operators, being integral
scalars plus nilpotents on each surviving factor.

Let $G$ index the remaining sites. For $T\subseteq G$ let $W_T$ be the
$O$-span of $f$ times products using each site of $T$ at most once on
integral inputs. Include the empty product. Start $T$ at any singleton
and put
\[
 U=W_T,\qquad V=O[X_i(c):i\in G\setminus T,\ c\text{ a basis element}]U .
\]
Then $P(U)=B_O$ and $V$ is finite over $O$. If $U\ne V$, some
$y=X_i(c)u$ with $u\in U$ lies outside $U+tV$. Otherwise the image of
$U$ in $V/tV$ is invariant under all generators, hence is everything,
contradicting Nakayama's lemma. Add $i$ to $T$. Since $P(y)$ is integral,
subtracting an old $u'\in U$ with $P(u')=P(y)$ gives a strict increase in
\[
 \dim_E\im(U\cap\ker P\longrightarrow V/tV).
\]
The new $V'\subseteq V$ suffices for this count. Under
$V'/tV'\to V/tV$ the new span maps onto a space containing the old
span and the independent class of $y-u'$. The count is at most $D-b$
since $V\cap\ker P$ is free of rank at most $D-b$. Thus any prescribed site lies in a
$T$ of size at most $D-b+1$ with $U=V$, whence $W_T=W_G$.

Every such $T$ contains all sites $j$ with $W_{G\setminus\{j\}}\ne W_G$.
Some site is outside one such $T$. Starting there shows that at most
$D-b$ sites are essential in this sense. For every other $j$, expand
$W_G$ using words avoiding $j$. By the test, $X_j(c)$ preserves $W_G$ and acts
on its reading modulo $t$ by multiplication by $c$. Starting at $f$
gives the claimed reuse with decoder $z\mapsto P(fz)$, since
$|G|-(D-b)\ge k-s$. In the original bases apply an $F$-linear retraction $E\to F$
coefficientwise to the matrix of this decoder, leaving the encoders
fixed. Each product coefficient is a finite sum. Hence this operation
commutes with $K$-scalars and preserves the required residues. Repeating one encoder gives
the order by \cref{thm:rec}.

For sharpness take $A=F[x]/(x^{s+2})$ and $B=F^2$. At $s+1$ inputs
encode the labels by $1,x$ and read degrees $0,s+1$. Over $\mathbb C$
this is the two-label case of the construction in~\cite[Theorem~3.4,
equation~(3.1)]{CGZ}. For $y$ in any full order, the constant coefficient in $x$ is integral over $\OO$, hence lies
in $\OO$. Subtracting it leaves a nilpotent. Thus no special fiber can
surject onto $F^2$, where $(0,1)$ is not a scalar plus a nilpotent.

For reuse take $A=F\times F[x]/(x^{s+1})$, $B=F^2$. Send $1$ to $1$
and $(0,1)$ to $(0,x)$ at $s$ sites and to $(0,1)$ elsewhere. Read
the first coordinate and the sum of coefficients in the second.
This passes on all basis words, but repeating any exceptional letter
$s+1$ times gives zero.
\end{proof}

In particular, the exponential Laurent delay in \cref{sec:length}
requires noncommutative sources, even though the target is commutative.

%% file: stable.tex
\section{Stable subrank and the first length}\label{sec:stable}
We first determine which semisimple targets survive at long lengths over the original field. By Artin--Wedderburn write
\[
 C=A/J(A)=\prod_i\End_{D_i}(V_i),\qquad n_i=\dim_{D_i}V_i,
\]
where the $V_i$ are right vector spaces over division $F$-algebras $D_i$.

\begin{theorem}\label{thm:semi}
For semisimple $B$, both witnesses in \cref{thm:rec} are equivalent to an injective $F$-linear multiplicative map $B\hookrightarrow C$. The image of $1$ may be a proper idempotent.
\end{theorem}
\begin{proof}
Given an embedding with unit image $e$, adjoin $F(1-e)$ to the image and project this direct sum onto $B$. Pulling back to $A$ gives an exact witness and hence an order witness.

For specialization compare the decomposition map for orders~\cite[Proposition 2.2 and Definition 2.3]{Nickel}. We retain the commuting division algebra actions. For the converse, let $R$ be a full order with $\Gamma=R/tR\twoheadrightarrow B$. Since $B$ is semisimple, it is a direct factor of $\Gamma/J(\Gamma)$. We embed this whole quotient in $C$.

On each $(V_i)_K$ take the $R$-stable lattice $L_i=R(V_i)_{\OO}$. It is finite free over $\OO$ and stable under the commuting right $D_i$-action. Hence $L_i/tL_i$ has the same $D_i$-dimension as $V_i$. Filter it by powers of $J(\Gamma)$. The action on the associated graded factors through $\Gamma/J(\Gamma)$. Choosing $D_i$-linear identifications of the graded spaces with the $V_i$ gives a map $\Gamma/J(\Gamma)\to C$.

To prove injectivity, let $R'$ be the image of $R$ in $C_K$ and $T$ the simultaneous stabilizer of the $L_i$ in $C_K$. As in \cref{sec:laurent}, both are full lattices, so $t^cT\subseteq R'\subseteq T$ for some $c\ge0$. If $x\in R$ represents a kernel element, it sends each filtration step into the next. Thus some power $x^N$ sends every $L_i$ into $tL_i$. Its image lies in $tT$, whence
\[
 x^{N(c+1)}\in tR+(R\cap J(A)_K)
 \qquad\text{since } t^{c+1}T\subseteq tR'.
\]
As $J(A)_K$ is nilpotent, the class of $x$ in $\Gamma$ is nilpotent. The kernel therefore contains no nonzero idempotent. Every nonzero ideal of a semisimple algebra contains one.
\end{proof}

\begin{corollary}[Stable value]\label[corollary]{cor:subrank}
The eventual exact and original-field Laurent subranks of $T_k(A)$ both equal $\sum_i n_i$. For geometric border subrank apply the same rule to $A_{\overline F}$ and its own radical. In particular \eqref{eq:value} holds.
\end{corollary}
\begin{proof}
Put $m=\sum_i n_i$ and $d=\dim A$. An embedding $F^h\hookrightarrow C$ supplies $h$ nonzero orthogonal idempotents. Their images in each $V_i$ are in direct sum, and each idempotent acts nontrivially on some $V_i$. Thus $h\le m$. Diagonal matrix units attain $m$, giving $m$ labels at every length by \cref{thm:semi,thm:rec}.

If $m=d$, dimension suffices. Otherwise any larger diagonal restricts to $F^{m+1}$. Applying \cref{thm:rec} to this first forbidden target gives sufficient lengths $\kexact(d-m-1)$ and $\kval(d-m-1)$, respectively. For $A_{\overline F}/J(A_{\overline F})$, take a new Wedderburn decomposition. Its division algebras are copies of $\overline F$ and its column modules represent the simple modules once each.

It remains to compare the tests at a fixed length over an algebraically closed field $E$. The entries of the transformed tensor are polynomial in the entries of the local maps. For any polynomial map $p:E^a\to E^b$ we claim
\[
 y\in\overline{p(E^a)}
 \quad\Longleftrightarrow\quad
 p(z)\in y+tE[[t]]^b\quad\text{for some }z\in E((t))^a .
\]
For the reverse implication, a polynomial vanishing on the image vanishes identically after substitution of $p$, since $E$ is infinite. Evaluate at $z$ and reduce.

For the forward implication, close the graph in $\mathbb P^a\times\mathbb A^b$. Properness of the projection gives a closed point $x$ above $y$. On a standard affine chart of the graph closure containing $x$, the original parameters are $v_i/d$ with $v_i,d$ in the coordinate ring $S$ and $d\ne0$ in $S$. If $d(x)\ne0$, use constant parameters.

Otherwise we seek a curve through $x$ whose generic point lies on the original graph. Take a Noether normalization $R\subset S$. Clearing denominators in the minimal polynomial of $d$ over $\operatorname{Frac} R$ gives a nonzero constant term $g\in R\cap dS$. Choose a line through the image of $x$ on which $g$ does not vanish identically. Going down over the polynomial ring $R$ gives a prime inside the maximal ideal of $x$ contracting to the line ideal. The resulting integral curve is finite over the line and $d$ is nonzero at its generic point, since $g$ is. Normalize the curve and choose a point above $x$. Its local ring embeds in its completion $E[[t]]$, with $t$ a uniformizer, since the residue field is $E$. Now divide the $v_i$ by $d$ in $E((t))$. The graph identities give integral output with residue $y$.
\end{proof}

\para{Recovering the whole semisimple quotient}
For each simple $F$-algebra $S$, let $p_A(S)$ be the largest $h\ge1$ for which $S^h$ passes the exact test at all sufficiently large lengths, or zero if none does. By \cref{thm:rec,thm:semi} the original-field Laurent test gives the same answer. A single length works for all these tests. Targets of dimension greater than $d=\dim A$ fail automatically, so take the maximum of both bounds over $0\le s<d$. Write $C=\prod_i C_i$ with $C_i$ simple. Then
\[
 p_A(S)=\sum_i c(S,C_i),\qquad
 c(S,C_i)=\max\bigl(\{0\}\cup\{h\ge1:S^h\hookrightarrow C_i\}\bigr),
\]
allowing nonunital embeddings. Indeed, assign each copy to one factor where its unit survives. Simplicity gives injectivity there, and the assigned copies have orthogonal units. Conversely assemble the factor embeddings on disjoint sets of copies. For a fixed image $e$ of the unit, an embedding into $C$ is unital as a map into $eCe$. Compare Yu~\cite[Theorem~2.5(2)]{Yu}.

If $\dim C_i<\dim S$ its contribution vanishes. At equal dimension it contributes one exactly when $C_i\simeq S$, and zero otherwise. Descending in dimension and subtracting the contributions of larger factors therefore recovers every multiplicity. In general this is a uniqueness assertion. To compare two given algebras it suffices to test the finite list of their simple factors.

For instance $p_A(M_a(F))=\sum_i\lfloor n_i/a\rfloor$ for $a\ge1$, since each surviving copy uses at least $a$ orthogonal nonzero idempotents and disjoint diagonal blocks attain the bound. Thus matrix tests determine the multiset of widths. If the quotient is known to be split, this recovers it up to isomorphism.

%% file: socle.tex
\subsection{First stabilization for commutative algebras}

For a commutative algebra $A$ of dimension $d$ with $m$ local factors,
the exact and original-field Laurent subranks equal $m$ from
$d-m+1$ inputs on. Indeed, each simple block has width one. If $m<d$,
apply \cref{thm:commsharp} to the first forbidden target $F^{m+1}$
in \cref{cor:subrank}. For $m=d$ use dimension. For geometric border
subrank count the local factors after extension to $\overline F$.

For a commutative local algebra with maximal ideal $\mathfrak m$, write
$r$ for the largest integer with $\mathfrak m^r\ne0$, its socle degree.
Over $\mathbb C$, Chang, Gesmundo and Zuiddam~\cite[Proposition~3.1]{CGZ}
prove stabilization at one by $2r+1$ inputs and ask whether $r+p$
might suffice for a constant $p$. Cui~\cite[Theorems~5.3 and 6.1]{CuiIterated}
obtains extremal values for a broader class using path algebras.

\begin{theorem}[First length for two local families]\label{thm:socle}
For $r\ge1$ put
\[
 E_r=F[x]/(x^{r+1}),\qquad
 D_r=F[x,y]/(xy,x^{r+1},y^{r+1}).
\]
Both have socle degree $r$. Over any field, for $k\ge1$,
\begin{align*}
 \underline{\mathrm Q}(T_k(E_r))=1 &\iff k\ge r+1,\\
 \underline{\mathrm Q}(T_k(D_r))=1 &\iff k\ge 2r+1.
\end{align*}
At $k=2r$ the second algebra has border subrank two.
\end{theorem}

\begin{proof}
The surviving monomials are $1,x,\ldots,x^r$ and, for $D_r$, also
$y,\ldots,y^r$. The positive powers span a nilpotent ideal with quotient
$F$, hence the unique maximal ideal. Its $r$th power has basis $x^r$
or $x^r,y^r$, respectively. The unit alone gives one label at every length.

For $E_r$ encode the two coordinate vectors by $1,x$ at each of $r$
inputs and read the coefficients of $1,x^r$. For $D_r$ encode them by
$1,x$ at the first $r$ inputs and by $y,1$ at the last $r$.
Read the coefficients of $y^r,x^r$ in that order. In each construction
only the two constant words reach the selected coordinates. These exact
restrictions shorten to every smaller positive length by fixing the extra
inputs at $(1,1)$ and absorbing their images into the decoder.

Both algebras remain local over the algebraic closure, so the
dimension bound above gives one from $r+1$ and $2r+1$ inputs,
respectively. To bound the value at $2r$ for $D_r$, work over
$\overline F$. For a restriction to $h$ labels choose a hyperplane
at each input mapping into the maximal ideal. Every product using
$r+1$ such inputs vanishes. This property persists in the closure by
projectivity of the hyperplane parameters. Each coordinate hyperplane
must occur at least $r$ times for the diagonal target. Otherwise $r+1$
of the chosen hyperplanes contain vectors with that coordinate nonzero,
and filling the other sites with units contradicts vanishing.
Thus $rh\le 2r$.
\end{proof}

Taking $r>p$ rules out a uniform additive shift. The bound $d-m+1$
for commutative sources is sharp for every $d>m$ by adjoining $m-1$
scalar factors to $E_{d-m}$.

%% file: length.tex
\section{A change in recognition length}\label{sec:length}
For a target $B$ and an integer $u\ge0$, let $C(B,u)$ be the least positive length at which a Laurent restriction forces an order witness for every $A$ with $\dim A\le\dim B+u$. A restriction at length $k$ shortens by inserting units. Thus a successful restriction without a witness gives the strict bound $C(B,u)>k$.

Write $B_j=F[b]/(b^j)$ and $C_j(u)=C(B_j,u)$.

\begin{theorem}\label{thm:jump}
Over every field $C_2(u)=1$ and $C_3(u)=u+2$. For $u\ge10$,
\[
  2\cdot3^{\lfloor(u-2)/8\rfloor}< C_4(u)\le 2^{u+2}-1 .
\]
The upper bound holds for all $u\ge0$. The strict lower bound holds with $C_j(u)$ in place of $C_4(u)$ for every $j\ge4$.
\end{theorem}

\subsection{Upper bounds by common sections}
\para{The power test}
An order witness for $B_j$ exists exactly when $1,x,\ldots,x^{j-1}$ are linearly independent for some $x\in A_K$. Since $K$ is infinite, this independence says that the degree of algebraicity of $A$ is at least $j$~\cite[\S3.1 and Lemma~3.2.1(1)]{Romagny}. For necessity, lift $b$ to $x$ in the order. Dividing a putative relation by a coefficient of least valuation and reducing would give a nontrivial relation among $1,b,\ldots,b^{j-1}$.

Conversely, complete these powers of $x$ to a basis of $A_K$. Give $x^i$ weight $2i$ and each extra vector weight $2j-1$. Scaling a vector of weight $w$ by $t^{Nw}$ multiplies each structure coefficient from weights $a,b$ to $w$ by $t^{N(a+b-w)}$. Except for unit products and $x^r x^s=x^{r+s}$ with $r+s<j$, every nonzero coefficient has $a+b>w$. For large $N$ the scaled basis therefore spans a full order over $\OO$. In the special fiber the extra vectors span a square-zero ideal with quotient $B_j$.

For $B_2$, one test forces $\dim A\ge2$, so choose any nonscalar $x$. For larger $j$, normalize as in \cref{sec:laurent}. Here all positions are available, since we only need powers of one letter. Since $\dim\ker P\le u$, at $H_{j-1}(u+1)$ positions \cref{lem:hulls} gives a common section in $j-1$ interval hulls. Its value $x$ at $b$ has $P(x^i)$ integral with residue $b^i$ for $1\le i<j$. Together with $P(1)=1$ this proves independence. For $j=4$ this gives $H_3(u+1)=2^{u+2}-1$.

\para{The cubic lower bound}
For $k=u+1$ take a basis $1,e_1,\ldots,e_k,z$ with unit $1$ and
positive-degree products $e_i e_j=\operatorname{sgn}(j-i)z$, all
products of $z$ with positive degrees being zero. At position $i$
encode $1,b,b^2$ by $1,e_i,z$. Read every $e_i$ as $b$ and $z$ as
$b^2$, keeping $1$. Every radical element squares to zero, even after
extension, so the power test fails.

\subsection{A family of long Laurent tests}
For $B_4$ we use the first differing digit of ordered strings, as in the stepping-up construction~\cite[\S2]{CFS}. We construct a trilinear form that vanishes on the diagonal but has residue one on every increasing triple from a list of $2\cdot3^m$ vectors. Fix $m\ge1$. Let $V$ have coordinates $c,h_i,d_i,g_i$ for $1\le i\le m$, where $c$ occurs once and each $g_i$ is a pair. Put $d_0=c$ and use brackets for the $2\times2$ determinant. Define $D=\sum_i D_i$ by
\begin{align*}
 D_i(x,y,z)={}&h_i(x)\bigl(d_i(y)d_{i-1}(z)-d_{i-1}(y)d_i(z)\bigr)\\
               &+[g_i(x),g_i(y)]d_{i-1}(z).
\end{align*}
Both summands vanish on the diagonal, so $D(x,x,x)=0$. Set $w_0=(1,0)$, $w_1=(0,1)$, $w_2=(-1,1)$, so $[w_a,w_b]=1$ for $a<b$.

Take all ternary strings of length $m$ in lexicographic order, repeating each twice consecutively. Write $p_i$ for the integer represented by the first $i$ digits, $p_0=0$, and $s_i$ for digit $i$. Attach to each position the vector
\[
 c=1,\qquad d_i=t^{2p_i},\qquad h_i=t^{-2(p_i+p_{i-1})},
 \qquad g_i=t^{-p_{i-1}}w_{s_i}.
\]
Use $x<y<z$ for positions in this order, retaining repetitions of their attached vectors. For $x<y$ the series $G_i(x,y)=t^{p_i(y)-p_i(x)}$ is integral and has residue one exactly when the prefixes agree, zero otherwise. For $x<y<z$ substitution gives
\begin{align*}
 D_i(x,y,z)={}&G_i(x,y)^2G_{i-1}(x,z)^2-G_{i-1}(x,y)^2G_i(x,z)^2\\
 &+[w_{s_i(x)},w_{s_i(y)}]G_{i-1}(x,z)G_{i-1}(y,z).
\end{align*}
Since each string occurs twice, the endpoint strings differ. Let $i$ be their first differing digit. All three strings agree up to digit $i-1$, so at earlier digits the first two residues cancel and the determinant vanishes. At later digits every term contains a factor testing already distinct endpoint prefixes. At digit $i$ we have $s_i(x)\le s_i(y)\le s_i(z)$ and $s_i(x)<s_i(z)$. The second term has residue zero. The first and third terms detect equality and strict inequality, respectively, between $s_i(x)$ and $s_i(y)$. Hence $D(x,y,z)\equiv1\pmod t$.

\para{Associative realization}
Let $U_R\subseteq V^*$ be spanned by $c,d_i$ and $U_L$ by $c,h_i$ and both entries of each $g_i$. Set
\[
    W=F\oplus U_R\oplus U_L,\qquad A=F1\oplus V\oplus W\oplus F\omega .
\]
For $x,y\in V$ and $w=(a,f,g)\in W$ put
\[
 xy=(c(x)c(y),D(x,y,-),D(-,x,y)),\quad wx=f(x)\omega,\quad xw=g(x)\omega.
\]
All other positive-degree products vanish. The last and first slots of $D$ lie in $U_R$ and $U_L$, respectively. Both bracketings of $xyz$ give $D(x,y,z)\omega$, proving associativity. The cube of any radical element with degree-one part $x$ is $D(x,x,x)\omega=0$, even over $K$. Thus every element satisfies a polynomial of degree three, excluding an order witness for $B_4$. The dimension is $8m+6$.

Encode $1,b,b^2,b^3$ by $1$, the position vector, $(1,c,c)$ and $\omega$. Decode the four grades by scalar part, $c$, first coordinate of $W$ and coefficient of $\omega$. Degree at most two is immediate. In degree three the single $b^3$ and both orders of $b,b^2$ read correctly, and three copies of $b$ use the preceding computation. Higher degrees vanish. For $m=\lfloor(u-2)/8\rfloor$ we have $8m+6\le u+4$, so the $2\cdot3^m$ positions give the asserted strict lower bound.

\para{Raising the target length}
Pass from $A$ to $A\times F$ and from $B_j$ to $B_{j+1}$. In the old factor encode the new letter $b^j$ by zero and substitute $t^{j+1}$ for $t$ throughout the maps. On a word of total degree $a$ the old outputs are $y_i=[a=i]+t^{j+1}e_i$ with $e_i\in\OO$, $0\le i<j$. Encode degree $i$ by $t^i$ in the scalar factor. Its product $t^a$ supplies the additional linear output
\[
                       y_j=t^{-j}\Bigl(t^a-\sum_{i<j}t^i y_i\Bigr).
\]
The subtraction cancels $t^a$ for $a<j$, and the errors remain divisible by $t$ after division. Thus $y_j$ is integral with residue $[a=j]$. If every $x\in A_K$ has minimal polynomial of degree at most $j-1$, multiplying that polynomial by $X-c$ annihilates $(x,c)$ in degree at most $j$. The power test therefore still fails, and the dimension difference is unchanged. Iteration completes \cref{thm:jump}. We make no matching growth assertion for $j>4$.

%% file: pair.tex
\subsection{The same pair in both models}
Write $A_m$ for the $(8m+6)$-dimensional algebra $F1\oplus V\oplus W\oplus F\omega$ constructed above.

\begin{theorem}\label{thm:samepair}
Over every field, for $m\ge1$ and $k\ge1$, an exact restriction from $T_k(A_m)$ to $T_k(B_4)$ exists if and only if $k\le3m+3$. The last successful Laurent input count $L_m$ satisfies
\[
                  2\cdot3^m\le L_m\le m+2+\binom{3m+1}{m+1}.
\]
\end{theorem}
\begin{proof}
The ternary construction gives the Laurent lower bound.

\para{Reduction to triples}
Suppose either test succeeds at $k\ge4$. Write $J=V\oplus W\oplus F\omega$,
so $J^4=0$. At each site the reductions of integral inputs encoded
in $J_K$ form a subspace of codimension at most one. Indeed, if the
scalar row of the encoder is nonzero, scale that row to have a unit
pivot and integral entries. Every vector in the reduced kernel lifts
by solving for the pivot coordinate. In the exact case simply take
the kernel of the scalar row.

None of these subspaces contains a unit. Otherwise choose such a unit
and at three other sites choose nonzero elements in the intersections
with $\Span\{1,b\}$. Fill the other positions with $1$. The target
product has lowest degree at most three but the four radical encodings
make the source product zero. Thus the subspaces all equal $(b)$.

Scale each encoder so that $X_i(1)$ has scalar part one, compensating
in $P$. For each $i$ choose a lift of $b$ encoded in the radical and
write $v_i$ for the degree-one part of its encoding. Put
$H(x,y,z)=\lambda D(x,y,z)$, where $\lambda$ is the coefficient of
$b^3$ in $P(\omega)$. Inserting three such lifts among units gives
\[
 H(v_i,v_j,v_\ell)\equiv1\pmod t\qquad(i<j<\ell).
\]
In an exact test this is equality.

\para{The Laurent upper bound}
Assume $k\ge m+5$, since smaller lengths satisfy the bound.
Write $g=(g_1,\ldots,g_m)$ and $d=(d_0,\ldots,d_m)$.
For each $i\ge3$ divide $v_i$ by the unit $H(v_1,v_2,v_i)$.
The congruences persist and now $f(d(v_i))=1$ for $i\ge3$, where
$f(d(z))=H(v_1,v_2,z)$. Let $R$ be $d$ followed by projection
modulo $K d(v_3)$. This takes values in dimension $m$ and determines
$d$ on the hyperplane $f=1$.

Use $\OO$-affine combinations on successive nonempty intervals.
They preserve the triple congruences by multilinearity. On the last
$m+2$ positions the two-interval argument of \cref{lem:hulls},
applied to $(1,Rv_i)$, gives two such combinations $U,V'$ with
$d(U)=d(V')$. Thus $H(x,U,V')$ depends only on $g(x)$.
Since $H(v_1,U,V')$ has residue one, $g(v_1)\ne0$.
Let $L$ be $g$ modulo $K g(v_1)$, with target dimension $2m-1$.

Suppose $k-m-2>\binom{3m+1}{m+1}$. On the list $v_2,\ldots,v_{k-m-1}$
the three-interval argument gives successive combinations $X,Y,Z$
with $LX=LY$ and $RY=RZ$. Indeed use columns $(1,v_i)$ with the
first coordinate as decoder. In the splitting proof of \cref{lem:hulls}
keep the middle span $S$. Enlarge $A$ by the kernel of
$(a,x)\mapsto(a,Lx)$ and $B$ by the kernel of $(a,x)\mapsto(a,Rx)$.
At the root, subtracting the projected left endpoint represents the
middle columns by $(0,L(v_i-v_2))$. Their $\OO$-span is free of rank
at most $2m-1$. The corresponding count on the right is at most $m$.
Only the middle span needs to be finitely generated. The same split
drops a count in each nonsingleton child. Indeed a normalized common
column $(1,Y)$ now matches a prefix combination $(1,X)$ under the
first projection and a suffix combination $(1,Z)$ under the second.
The leaf bound in the absence of such a match is $\binom{3m+1}{2m}$.

Now $g(X)-g(Y)$ is proportional to $g(v_1)$, and $d(Y)=d(Z)$ since
both intervals start at or after position three. Hence
$H(Y,Y,Z)=H(Y,Y,Y)=0$. Both $H(-,Y,Z)$ and $H(-,U,V')$ factor
through $g$. Applying them to $X-Y$ gives
\[
 H(X,Y,Z)H(v_1,U,V')
 =\bigl(H(X,U,V')-H(Y,U,V')\bigr)H(v_1,Y,Z).
\]
The lists share position $k-m-1$, but only $Z$ can overlap $U$.
These two never occur in the same triple. Every triple displayed has
residue one, giving $1=0$.

\para{The exact upper bound}
In this case $D(v_i,v_j,v_\ell)=\gamma=\lambda^{-1}$ for $i<j<\ell$.
Consider the two lists
\[
        (1,g_1(v_i),\ldots,g_m(v_i)),\qquad
        (1,d_0(v_i),\ldots,d_m(v_i)).
\]
At each $j$ the first vector lies outside the span of its predecessors or the second lies outside the span of its successors. Otherwise the two span relations are affine combinations. The second gives $D(v_i,v_j,v_j)=\gamma$ for all $i<j$, since the last slot uses only the $d$-coordinates. With the last two slots equal, the first uses only the $g$-coordinates, so the first relation gives $D(v_j,v_j,v_j)=\gamma$, a contradiction. Counting dimension increases from opposite ends gives $k\le(2m+1)+(m+2)$.

\para{Attaining the bound}
Set $n=3m+3$. We first construct $x_0,\ldots,x_{n-1}\in V$ with $D(x_r,x_s,x_u)=1$ for $r<s<u$. Write $d=d_1$, $h=h_1$ and $g_1=(p,q)$. Using the three vectors $w_0,w_1,w_2$ above, set
\[
\begin{array}{c|rrrrr}
 r&0&1&2&3&\ge4\\ \hline
 c(x_r)&0&-1&0&1&1\\
 d(x_r)&0&0&1&1&1\\
 h(x_r)&1&1&1&0&0\\
 g_1(x_r)&w_0&w_0&w_0&w_1&w_2
\end{array}
\]
For $2\le i\le m$ put
\[
 d_i(x_r)=\mathbf1_{\{4\le r\le n-i\}},\qquad
 h_i(x_r)=\mathbf1_{\{r\ge2i+2\}},\qquad
 g_i(x_r)=
 \begin{cases}
 0&r<2i,\\
 w_{\min(r-2i,2)}&r\ge2i .
 \end{cases}
\]
If $r\le3$, only $D_1$ contributes. The table gives its two summands as $\mathbf1_{\{s\le2\}}$ and $\mathbf1_{\{s\ge3\}}$. If $r\ge4$, then $D_1=0$. Put $a=\lfloor r/2\rfloor$ and $z=n+1-u$. For $i\ge2$ the determinant of $g_i(x_r),g_i(x_s)$ is $\mathbf1_{\{i=a\}}$, while
\[
 d_i(x_s)d_{i-1}(x_u)-d_{i-1}(x_s)d_i(x_u)=\mathbf1_{\{i=z\}} .
\]
Since $h_i(x_r)=\mathbf1_{\{i<a\}}$ and $d_{i-1}(x_u)=\mathbf1_{\{i\le z\}}$, exactly the term at $\min(a,z)$ contributes one. This index is at least two and at most $m$, since $a>m$ implies $u\ge r+2\ge2m+4$.

To read all four powers, put $H=h+q$ and let $e_c,e_q\in V$ be the coordinate vectors for $c,q$. At position $r$ encode $1,b,b^2,b^3$ by $1,Y_r,Z_r,\omega$, where
\[
 Y_r=x_r+(0,-c(x_r)d,c),\qquad
 Z_r=\begin{cases}
 e_c+(0,0,H)&r=0,\\
 (0,d,H)&r>0 .
 \end{cases}
\]
Decode $\lambda\,1+x+(a,f,g)+\mu\omega$ as
\[
             \lambda+H(x)b+\bigl(f(e_c)+g(e_q)\bigr)b^2+\mu b^3 .
\]
This reads single letters correctly since $H(x_r)=1$. For $r<s$, the top coefficient of $Y_rY_s$ is $c(x_r)(1-d(x_s))=0$. Its decoded quadratic coefficient is
\[
 h(x_r)d(x_s)+[g_1(x_r),g_1(x_s)]-p(x_r)c(x_s)=1
\]
by the table, using $D(x_r,x_s,e_c)$ and $D(e_q,x_r,x_s)$. Also $Y_rZ_s=H(x_r)\omega=\omega$. For $r>0$ we have $Z_rY_s=d(x_s)\omega=\omega$, while $Z_0Y_s=\omega+e_c x_s$. The extra product decodes to zero since $D(e_c,x_s,e_c)=D(e_q,e_c,x_s)=0$. Every $Z_rZ_s$ vanishes since $H(e_c)=0$.

Three $Y$'s give $\omega$ by construction. A triple containing a $Z$ vanishes by degree unless its only $Z$ is $Z_0$ in the first slot, when $D(e_c,-,-)=0$ gives the same conclusion. Finally $\omega J=J\omega=J^4=0$. This checks all basis words, and shortening gives every smaller positive length.
\end{proof}

%% file: quartic.tex
\subsection{A polynomial bound for every source}

Could the worst-case exact threshold for $B_4$ also grow exponentially? The next theorem gives a polynomial upper bound.

\begin{theorem}[Polynomial exact recognition, computer-assisted]\label{thm:quartic}
Let $D=3\dim A$ and put
\begin{align*}
 R_D(z)&=(6D^4+1)\big((2D+1)(z+1)+1\big),\\
 K_D&=(D+4)\big(2(2D+1)^3+1\big),&
 P(D)&=R_D(R_D(K_D)).
\end{align*}
Over every field, if $k\ge P(D)$, then $T_k(A)$ restricts exactly to $T_k(B_4)$ if and only if $A$ contains a nilpotent $y$ with $y^3\ne0$.
\end{theorem}

\begin{proof}
The nilpotent condition is precisely the existence of the exact witness in \cref{thm:rec}. Indeed, if $y$ has nilpotency index $a\ge4$, then $F[y]\simeq F[X]/(X^a)$ surjects onto $B_4$. Conversely lift $b$ through a witness to $u\in A$. Its minimal polynomial is $X^a f(X)$ with $f(0)\ne0$ and $a\ge4$, since it annihilates $b$. Then $u f(u)$ is nilpotent and its cube maps to $b^3 f(0)^3\ne0$. A witness gives every length.

For the other direction we use the following formally proved implication from the accompanying archive, \texttt{Quartic.obstruction}. Let $B$ be a nonzero commutative algebra of dimension at most four, with a character $\chi\colon B\to F$ such that $\chi(v)=1$ implies $v$ is a unit. Suppose $x^4=0\ne x^3$ in $B$. If every nilpotent of $A$ cubes to zero, no ordered list of at least $P(D)$ linear maps $B\to A$ with a linear decoder can realize all products as in \eqref{eq:test}.

Apply this implication with $B=B_4$, $\chi$ the constant coefficient and $x=b$. An element with constant coefficient one is a unit by a finite geometric series. The basis $1,b,b^2,b^3$ gives the dimension and the two power conditions. The list is $(X_1,\ldots,X_k)$ in input order, starting the encoded and target products at $1$. This is exactly the hypothesis called \texttt{Can} in the formal proof. Thus a successful test forces the required nilpotent.
\end{proof}

\para{Guide to the formal implication}
The Lean proof starts at \texttt{Quartic.obstruction} in
\texttt{verification/quartic/Proofs}. The two occurrences of $R_D$
pay for splitting matrix blocks. The inner cost $K_D$ pays for
comparing five intervals once those blocks are triangular.

\para{Two selections}
Write $J=J(A)$. Every matrix block of $A/J$ has width at most three.
Otherwise a shift of size four lifts to an element whose fourth power
lies in $J$ and whose cube is nonzero. The lift is nilpotent.

Keep an interval and replace each exterior separately by a linear
combination of words whose target products combine to $1$. In each block
under consideration either both exterior products project to zero or
a row $v$ and a linear functional $f$ satisfy
\[
                  f(vZ)=\chi(b)
\]
on all pairs of projected and target products $(Z,b)$ on the interval.
Here rows, functionals and dimensions are over the block's division
algebra, with $\chi(b)$ viewed in its center. At each cut in a block
with this reading, take the span of $v$ times prefix
products. A suffix with target $1$ gives a functional on this span
with a kernel of codimension one. Each letter carries the span and
its kernel into the next such pair. These flags can vary with the cut.

Here is the count in \texttt{QSel.select} and \texttt{QSel.find}.
Set $C=3D^2$. For each of at most $D$ blocks, exclude the first
and last $DC$ candidate intervals on which the row test fails, or
all such intervals if there are fewer. Among $2D^2C+1=6D^4+1$
candidates one remains. For every block failing there, enough
failures on both sides remain to annihilate the two exterior
projections. Each surviving block has at most two exceptional cuts
to avoid when choosing a split. Of $2D+1$ disjoint runs of $z+1$
cuts one therefore gives $z$ inputs for all blocks. Allowing one
extra position per candidate gives $R_D(z)$.

The first selection splits width two into $1+1$ and width three
into $1+2$ or $2+1$. To preserve products across these cuts,
\texttt{QRun.first} uses two copies of $A$. For orthogonal idempotents
$p,q,r$ lifting the three width classes, in order, the two adjusted
products $L,R$ recover the source product, including both exteriors, as
\[
                   qL+rL+pLp+pRq .
\]
The original decoder now gives the target product. Here $pAr=0$ since $pAr\subseteq J$ and $Jr=0$
(\texttt{QStruct.result}, \texttt{QRun.joiner\_eq}).
On the subalgebra of $A\times A$ respecting the splits,
\texttt{QRun.second} splits the remaining width-two diagonal blocks.
The product algebra has dimension at most $D$ and inherits the
condition on cubes of nilpotents.

\para{Why five intervals suffice}
In the triangular subalgebra the diagonal kernel $I$ consists of
nilpotents and the quotient has no nonzero nilpotents. Every
element of $I$ cubes to zero. We need no assumption that $I^3=0$.
The packet and normalization steps (\texttt{QMark.marks},
\texttt{QGauge.impossible}) group inputs into packets of $d+4$,
where $d\le D$ is the triangular algebra dimension. Each supplies a
default for $1$ and a mark in $I$ for $x$. Normalization retains
at least $(2d+1)^2$ consecutive packets by \texttt{QFinish.cost}.
Their defaults fix an idempotent $e$ on both sides, and an adjusted
decoder $g$ reads products between copies of $e$. In each of five
successive intervals take a linear combination of words with exactly
one mark. The span argument (\texttt{QFive.partition},
\texttt{QFive.Rep.span}) lets us choose the combinations $m_i\in I$
to represent $x$ with the same $em_ie=a$.

Let $U_{ij}$ be the intervening default product, with empty product
$1$. Put $c_{ij}=g(ae m_i(U_{ij}-e)m_j e)$. For $i<j<k$,
\[
 x^3=g(e m_i U_{ij} m_j U_{jk} m_k e)=c_{jk}-c_{ij}.
\]
To see the second equality, set
\[
 u=e m_i(U_{ij}-e),\quad v=(1-e)m_j e,\quad
 w=(U_{jk}-e)m_k e,\quad z=(1-e)m_j(1-e).
\]
In the decomposition given by $e,1-e$, these lie in the upper right,
lower left, lower left and lower right corners, respectively. All lie
in $I$. Taking the $e$-corner of $(a+u+v)^3=0$ and
$(u+w+z)^3=0$ gives $auv+uva=0$ and $uzw=0$, since $a^3=0$.
Expanding each intervening product as $e+(U-e)$ now gives the
identity (\texttt{QFive.cubic\_read}). Comparing triples $123,124$
and then $245,345$ yields $c_{23}=c_{24}=c_{34}$. Triple $234$
forces $x^3=0$, the desired contradiction.
\para{Comparing the two thresholds}
The polynomial $P(D)$ has degree fourteen, since $K_D$ has degree four
and each application of $R_D$ adds five. For $\dim A\le4+u$ its
nonnegative coefficients give $P(3\dim A)\le P(3(u+4))$. For this
same budget the Laurent length in \cref{thm:jump} grows exponentially
in $u$. For $m=2$ the same $22$-dimensional source in
\cref{thm:samepair} already separates the two tests at every length
from ten through eighteen.

%% file: classify.tex
\subsection{Which targets separate the two models?}\label{sec:family}
We now fix the family $A_m$ and vary the target. The decisive test is
whether the cube vanishes as a polynomial on the radical. We use commuting
coordinates in a basis, so even over a finite field we can test the identity
over $K=F((t))$.

\begin{theorem}[Fixed targets]\label{thm:family}
Fix $B$ over any field $F$ and put $I=J(B)$. Consider the conditions
\[
                 B/I\simeq F,\qquad I^4=0,\qquad \dim I^3\le1 .
\]
These conditions are equivalent to success at six inputs for some $A_m$
in the exact model, and also in the Laurent model. Six is optimal in
both tests. For $B=F\times F$ and every $m\ge2$, each test succeeds
exactly for $k\le5$. When the three conditions hold, we have two cases.
\begin{enumerate}
\item If $x^3=0$ for all $x\in I_K$, then for each sufficiently
large $m$ one exact encoder and decoder work at every length.
\Needspace{7\baselineskip}
\item Otherwise the last successful exact and Laurent input counts grow
linearly and exponentially in $m$, respectively. More precisely,
put $r=\dim B-1$. If $r^2+r+4r^2\ell+2\le m$ for $\ell\ge1$, these
counts $e$ and $v$ satisfy
\[
    2\ell\le e\le 3m+3,\qquad
    2^{\ell+1}\le v\le m+2+\binom{3m+1}{m+1}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Take a Laurent test at six inputs. At each site choose a hyperplane
$H_i\subset B$ whose elements lift to integral inputs encoded in the
source radical over $K$. Indeed, scale the scalar row of the encoder
to have a unit entry and reduce its kernel, lifting by solving for the
pivot coordinate. For a zero row take any hyperplane. Fill unused
positions with target units. Since the fourth radical power vanishes
and the third lies in $K\omega$, we have, in increasing index order,
\[
 H_iH_jH_\ell H_s=0,\qquad H_iH_jH_\ell\subseteq L,\quad \dim L\le1.
\]
Here products denote spans. The same $L$ works for every triple since
all such decoded lifts belong to $P(K\omega)\cap B_{\OO}$ before reduction.

Stop immediately before the first zero prefix product of the first four
hyperplanes, starting with $F1$. A nonzero $p$ in that prefix satisfies
$pH_i=0$ for the next site. Thus $pB=Fp$, giving a character
$\epsilon\colon B\to F$. At most three $H_i$ differ from $U=\ker\epsilon$,
since four such hyperplanes would supply a product of nonzero character.
Hence $U^3\subseteq L$. If four hyperplanes equal $U$, then $U^4=0$.
Otherwise the three differing ones supply a triple in $L$ of nonzero
character, forcing $U^3=0$ since $U^3\subseteq\ker\epsilon$. Thus $U$ is nilpotent with quotient $F$,
so $U=I$.

\para{Why five inputs can mislead}
The target $F\times F$ fails the first condition. For $m\ge2$, let
$p,q$ be the two coordinate vectors of $g_2$, and let $u,v$ be
the coordinate vectors of $d_1,c$, respectively. Encode the two
primitive idempotents at the five sites by the rows
$(p,q,u,1,1)$ and $(1,1,1,v,v)$. Read the $\omega$ coefficient
and the scalar coordinate of $W$, in that order. Among the possible
triples of degree-one letters only $D(p,q,u)=1$ contributes. Only
the pair $vv$ has nonzero scalar coordinate in $W$. Thus the two
constant words give the two idempotents and all mixed words read
zero. This exact test also works over $K$. Shortening gives the claim.

\para{Encoding the radical}
Assume the three conditions. Write $uvw=T(u,v,w)\eta$ on $I$, with
$\eta$ spanning $I^3$, taking $T=0$ and $\eta=0$ if $I^3=0$. Send
$1$ to $1$ and $u\in I$ to $X_i(u)\in V$ at each site. It suffices to
arrange
\[
 D(X_i(u),X_j(v),X_\ell(w))\equiv T(u,v,w)\qquad(i<j<\ell),
\]
where $\equiv$ means equality or integral agreement in residue.

Indeed, put $r=\dim I$ and set all unused entries to zero.
Reserve $r^2$ consecutive levels $a=2,\ldots,r^2+1$ for ordered
pairs $(b,c')$, setting $g_a=(0,u_b)$ and $d_{a-1}=u_{c'}$ at the
corresponding level. Store the $r$ single coordinates in the $h_a$
of the next $r$ levels. These levels contribute zero to encoded
triples. In the third component $D(-,X_i(u),X_j(v))$ of the pair
product, evaluation at the first coordinate vector of the indicated
$g_a$ gives $u_bv_{c'}$. Thus the decoder recovers single letters
and pair products by linearity. Read $1$ as $1$ and $\omega$ as
$\eta$. Four or more radical letters vanish on both sides.

For the terms of $T$ use levels $a=r^2+r+3+2j$ for $j\ge0$.
Each has its own $h_a,g_a,d_a,d_{a-1}$. Thus $n$ such levels
fit whenever $r^2+r+2n+2\le m$.

If the formal diagonal of $T$ vanishes, $T$ is a sum of differences
of simple tensors under adjacent swaps. Indeed, the coefficients for
each multiset of basis indices sum to zero, and one can sort each
word by such swaps. For linear forms $a,b,c$ the difference from
swapping the first two factors of $a\otimes b\otimes c$ uses one level
with $g=(a,b)$ and $d_{\rm prev}=c$. Swapping the last two uses
$h=a,d=b,d_{\rm prev}=c$, where $d_{\rm prev}$ denotes the preceding
$d$ coordinate. These encodings are independent of the site.

\para{Growing lengths}
For arbitrary $T$ treat each term $a\otimes b\otimes c$ separately.
For an exact test use one level per possible first position $p$.
Put $d_{\rm prev}=c$ everywhere and set $g$ to $0,(a,0),(0,b)$
before, at and after $p$, respectively. Precisely the level for the
first position of each triple contributes.

For $2\cdot2^\ell$ Laurent inputs use the binary strings of length $\ell$
in lexicographic order, most significant bit first, each twice. For each digit, with preceding prefix number $p$
and current bit $e$, take two levels, using brackets for indicators
\[
\begin{array}{c|cccc}
 &h&d&d_{\rm prev}&g\\ \hline
 1 &[e=0]t^{-2p}a &[e=0]t^p b &[e=1]t^p c &0\\
 2 &0&0&t^{2p}c&t^{-p}([e=0]a,[e=1]b).
\end{array}
\]
On a triple of positions $i<j<q$ the exponents are $p_j+p_q-2p_i$ and
$2p_q-p_i-p_j$. Both are positive unless the prefixes agree.
At the first differing digit the bits are $001$ or $011$, so exactly
the first or second level contributes the desired term in residue.
Earlier digits contribute zero. Expand $T$ in its first two
coordinates to use at most $r^2$ simple terms. For $k=2\ell$ exact
inputs or $2\cdot 2^\ell$ Laurent inputs this takes at most
$n=2r^2\ell$ levels in either construction. We can in particular
realize six exact inputs for sufficiently large $m$.

Under the three conditions the nilpotents of $B_K$ are precisely $I_K$,
since $I_K^4=0$ and $B_K/I_K\simeq K$. If the cube polynomial is
nonzero, some $x\in I_K$ has $x^3\ne0$, as $K$ is infinite. Hence
$K[x]\simeq K[b]/(b^4)$. Extend scalars to $K$ in either test.
For the Laurent test rename its parameter $z$ and use the coefficientwise
inclusion $F((z))\subseteq K((z))$, keeping $x$ constant in $z$.
Restrict the inputs to $K[x]$ and project the output onto it. The upper bounds
of \cref{thm:samepair} over $K$ give the two upper estimates.
Taking the largest admissible $\ell$ gives the claimed growth rates.
\end{proof}

%% file: semisimple.tex
\section{Recognition of semisimple targets}\label{sec:open}
How long can matrix multiplication retain one label beyond its stable subrank? Fix an algebraically closed field $\Omega$. For $q\ge2$ put
\[
 \beta(q)=\min\{k\ge1:\underline{\mathrm Q}(T_k(M_q(\Omega)))=q\}.
\]
The minimum exists by \cref{cor:subrank}. A successful test shortens by inserting units. Over $\mathbb C$, Cui~\cite[Theorems~6.1 and 8.3]{CuiIterated} gives a factorial-scale upper bound on $\beta(q)$ and the sharp threshold for monomial degenerations of cycles. We recall the construction because it gives a lower bound for arbitrary degenerations and marks every site in the sense used below.

Take $F=\Omega$. A \emph{width-$q$ Laurent realization} of the $h$-label diagonal at $n$ sites consists of matrices $X_i(e_j)\in M_q(K)$ whose traces of products are integral and satisfy
\[
 \tr\big(X_1(e_{j_1})\cdots X_n(e_{j_n})\big)
 \equiv [j_1=\cdots=j_n]\pmod{t}
\]
for every word in the $h$ labels. Brackets denote an indicator.

\begin{proposition}\label[proposition]{prop:cycle}
For $q\ge2$, $\beta(q)\ge\binom{q+1}{2}$.
\end{proposition}
\begin{proof}
The trace pairing identifies the output with the last input of the cyclic trace form. Pair the output on the diagonal algebra with its last input by the sum of coordinatewise products. Thus realizing the diagonal at $n$ sites by a trace of $q$-square matrices gives a test at $n-1$ inputs. We use Laurent tests by \cref{cor:subrank}.

\para{Keeping one extra label}
For related cycle degenerations see~\cite[\S5.2]{CLVW} and~\cite[Proposition 4.6]{CGZ}.
We use Cui's ordering of pairs~\cite[Theorem~8.3]{CuiIterated}
with potentials in $\{0,1\}$. Fix $2\le n\le\binom{q+1}{2}$.
Assign to the bonds the first $n$ unordered pairs from $\{1,\ldots,q+1\}$ in order of increasing endpoint sum, breaking ties arbitrarily. At bond $i$ use $q$ colours $c_i(x)$, identifying just the assigned pair. Let $\phi_i$ be the indicator of its larger endpoint. At site $i$ encode label $x$ by
\[
             t^{\phi_i(x)-\phi_{i-1}(x)}e_{c_{i-1}(x),c_i(x)}
\]
with cyclic indices. Constant words have trace one.
For a mixed word of nonzero trace, record the changes in bond order as
$x_0,\ldots,x_p=x_0$. Each change crosses its assigned pair.
Consecutive edges share a label, so their sums
increase strictly, giving $x_j<x_{j+2}$. Hence $p$ is odd and
\[
 x_1<x_3<\cdots<x_p=x_0<x_2<\cdots<x_{p-1}.
\]
Each change $x\to y$ contributes $\phi_i(x)-\phi_i(y)$ to the exponent,
$+1$ for a descent and $-1$ for an ascent. There is one more descent
than ascent, so every such trace is $t$. The tensor thus reduces to the diagonal.
Taking $n=\binom{q+1}{2}$ gives the claim.
\end{proof}

\para{One rank-one site}
Let $C_{\rm mark}(q)$ be the largest number of sites in a width-$q$ Laurent realization of the $(q+1)$-label diagonal with one \emph{marked} site. This site encodes each label $j$ by a rank-one matrix $v_j\ell_j$, so it reads the remaining product $Z$ by $\tr(Zv_j\ell_j)=\ell_j Z v_j$.

Write $Z_w$ for the product encoding word $w$ on the remaining $k$ sites. A prescribed column $v_j$ admits a closing row exactly when
\[
 \sum_w c_w Z_wv_j=0,\quad c_w\in\OO
 \qquad\Longrightarrow\qquad c_{j^k}\in t\OO.
\]
Indeed this says that $Z_wv_j\mapsto[w=j^k]$ defines a reading on the $\OO$-span. Lift it on a free basis and extend over $K$ to get the row.

Thus the encoders admit a marked closing site exactly when each $j$ has finitely generated $\OO$-modules $L_i^j\subseteq K^q$ at cuts $0\le i\le k$ with surjective $\OO$-linear readings $f_i^j:L_i^j\to\Omega$ satisfying
\[
 X_i(e_a)L_i^j\subseteq L_{i-1}^j,\qquad
 f_{i-1}^j(X_i(e_a)w)=[a=j]f_i^j(w).
\]
Take spans of encoded suffixes acting on $v_j$ and read by prepending the constant $j$ prefix and applying $\ell_j$ modulo $t$. These can be full lattices by adding $t^{(i+1)N}\OO^q$ at cut $i$, with $N$ larger than all pole orders of letters and prefix rows. Conversely take $v_j$ reading one at cut $k$ and iterate to obtain the relation test. For prescribed endpoint factors the same equivalence holds with the extra conditions
$v_j\in L_k^j$, $f_k^j(v_j)=1$ and $\ell_j x\in\OO$ with residue
$f_0^j(x)$ for $x\in L_0^j$. Iterating the arrows gives the prescribed
reading. Thus $C_{\rm mark}(q)$ counts the maximum number of cuts.

The matrix question controls recognition of every semisimple target over $\Omega$. Write
\[
 A/J(A)=\prod_b M_{q_b}(\Omega),\qquad B=\prod_{j=1}^h M_{p_j}(\Omega),\qquad
 C_A=\max_b C_{\rm mark}(q_b).
\]
Set $C_{\rm mark}(1)=1$, since a scalar cycle with at least two sites has flattening rank at most one. Put $d=\dim A$.

\begin{proposition}\label[proposition]{prop:readout}
If $B$ admits no multiplicative linear embedding in $A/J(A)$, even allowing a proper idempotent as the image of $1$, then every Laurent restriction from $A$ to $B$ satisfies
\[
                k\le [1+(d-1)h]C_A .
\]
For $q\ge2$ put $D(q)=1+\sum_{m=1}^{q-1}\min\{q+1,m^2\}$. Then
\[
 \binom{q+1}{2}\le C_{\rm mark}(q)\le\beta(q)
 \le D(q)C_{\rm mark}(q)+1 .
\]
\end{proposition}
\begin{proof}
The construction in \cref{prop:cycle} marks every site, and a marked cycle on $n$ sites gives $n-1$ successful inputs. Thus $\binom{q+1}{2}\le C_{\rm mark}(q)\le\beta(q)$.

\para{Rank descent}
Work over any finite extension $E/K$, with valuation ring $V$ and residue field $\Omega$.
By completeness, choosing a uniformizer identifies $E$ with a Laurent series field over $\Omega$.
The same closing test and maximum therefore apply, using the maximal ideal of $V$ in place of $t\OO$.

For each $j$ keep a $V$-linear combination $z_j$ of encoded suffixes of the same length on letters in $B$ for which the same combination of target products reduces to a nonzero matrix in block $j$. Thus $z_j\ne0$ by decoding with preceding units. Start at the last input, say with $z_j=X_k(1)$. Let $\ell(z)$ be the composition length of the left module $A_Ez$.

Whenever at least $C_A$ inputs remain to the left, extending the suffixes through the next $C_A$ can strictly lower $\sum_j \ell(z_j)$. Take simple quotients $\rho_j:A_Ez_j\twoheadrightarrow E^{q_b}$ with action $\pi_b$ of source block $b$, using nilpotence of $J(A)_E$ and the split quotient. In block $j$ send a nonzero vector in the image of the reduced target combination to the column of ones by a change of basis. Assign its diagonal units to $b$. Some $b$ receives more than $q_b$, else block diagonal placement embeds $B$.

Take $q_b+1$ such letters and let $X_w$ encode word $w$ on the new inputs. The encoders $\pi_bX_i$ cannot close on $C_A+1$ sites with columns $\rho_j(z_j)$ for letters $g=(j,l)$. Since $\pi_b(X_w)\rho_j(z_j)=\rho_j(X_wz_j)$, the relation test gives, for some $g$,
\[
 y=\sum_w c_wX_wz_j\in\ker\rho_j,\qquad c_w\in V,\qquad c_{g^{C_A}}\in V^\times.
\]
Replace $z_j$ by $y$. In block $j$ only the constant $g$ word contributes to row $l$. It multiplies the old nonzero row by the residue of $c_{g^{C_A}}$. Thus the block remains visible while $\ell(y)<\ell(z_j)$. Extend the other suffixes by units, which can only shrink their left ideals. Thus for the starting suffixes
\[
 \left\lfloor\frac{k-1}{C_A}\right\rfloor\le\sum_j(\ell(z_j)-1)\le(d-1)h,
\]
giving the first bound.

\para{Starting ranks for matrices}
Take $A=M_q$, $B=\Omega^{q+1}$ and $k=\beta(q)-1$. Here $\ell(z)=\rank z$, since $M_q(E)z$ is a sum of $\rank z$ copies of the column module. Choose starting suffixes one label at a time. With $r$ labels left, their $X_k(e_j)$ span a projective $(r-1)$-plane by decoding with preceding units. Put $m=\lfloor\sqrt{r-1}\rfloor$. Over $\overline K$ the plane meets the rank-$\le q-m$ locus by the projective dimension theorem, since on a chart with an invertible $(q-m)$-minor the Schur complement imposes only $m^2$ equations. Fix a valuation extending that of $K$ and scale the coefficients to minimum valuation zero. Keep the combination for one label with unit coefficient and remove that label. Take $E$ containing all coefficients used.

Thus for each $1\le m<q$ only the last $m^2$ choices can exceed rank $q-m$. Hence
\[
 1+\sum_j(\rank z_j-1)
 =1+\sum_{m=1}^{q-1}\#\{j:\rank z_j>q-m\}\le D(q),
\]
giving $\beta(q)-1\le D(q)C_{\rm mark}(q)$.

\end{proof}

Thus polynomial bounds on $C_{\rm mark}(q)$, on $\beta(q)$ and on the geometric recognition length for all semisimple targets in terms of $\dim A$ are equivalent. Indeed $h\le\dim A$ whenever a restriction exists. An embedding gives restrictions at all lengths by \cref{thm:semi,thm:rec}, and geometric closure agrees with the Laurent test by \cref{cor:subrank}. Conversely take $A=M_q$ and $B=\Omega^{q+1}$.

\subsection{A quasipolynomial bound}
The key is to keep several labels readable on a single lattice. Two groups
can share lattices after splitting the chain into a controlled number of
intervals. Combining comparable groups limits the number of such steps.

\begin{theorem}[Quasipolynomial recognition]\label{thm:merge}
Put $U(h)=[2(1+\lfloor h^2/2\rfloor)]^{\lceil\log_2 h\rceil}$. Then
\[
 C_{\rm mark}(q)\le U(q+1),\qquad
 \beta(q)\le D(q)U(q+1)+1\qquad(q\ge2).
\]
Over $\Omega$ let $B$ have $h$ simple matrix factors and zero radical.
Write $d=\dim A$ and let $\ell$ be the composition length of the left
regular module of $A_K$. A geometric restriction to $T_k(B)$ gives
one exact encoder and decoder at every length if
\[
 k>[1+(\ell-1)h]\,U\bigl(\min\{h,1+\lfloor\sqrt d\rfloor\}\bigr).
\]
In particular $k>d^2 U(1+\lfloor\sqrt d\rfloor)$ suffices uniformly,
and $k>[1+(d-1)h]U(h)$ suffices for fixed $h$.
\end{theorem}
\begin{proof}
We count each matrix factor as one label, regardless of its size.
Consider $a$ selected factors with $\sum_j p_j>q$ and a sequence of
linear maps $X_i\colon B_K\to M_q(K)$.
Say a group of labels \emph{shares lattices} on an interval of cuts if
there is one full lattice at each cut for the group. Each arrow $X_i(x)$,
$x\in B$, sends the lattice at $i$ into that at $i-1$. For each label
$j$ we require at every cut a nonzero linear map from the residue space
to $\Omega^{p_j}$ satisfying
\[
             f_{i-1}^j\overline{X_i(x)}=x_j f_i^j .
\]
We show that if each singleton has such lattices, there are at most
$U(a)$ cuts. For marked cycles take $a=q+1$ and $p_j=1$, using the
closing test. This gives the bounds on $C_{\rm mark}$ and $\beta$
by \cref{prop:readout}.

\para{Comparing two groups}
Suppose groups of sizes $u,v$ share lattices $H,N$ respectively on the
same interval. At each cut choose a basis by elementary divisors, writing
\[
 H=\bigoplus_r\OO b_r,\qquad N=\bigoplus_r\OO t^{-\ell_r} b_r .
\]
For an arrow entry from exponent $x$ to exponent $y$, the valuation
in the $H$ bases is at least $\max(0,x-y)$ by preservation of both lattices.
Thus residue arrows never decrease exponents in $H$ and never increase them in $N$.

Give each $H$ map the largest exponent of a basis vector with nonzero
image, and each $N$ map the smallest. Along the arrows the former weights
are nondecreasing and the latter nonincreasing. Indeed, taking $x=1_B$,
a nonzero source image needs a contributing destination image.
Split the interval whenever a comparison $<,=,>$ between opposite groups
changes. This gives at most $1+2uv$ pieces.
On each piece draw the closed interval from the least to the greatest
weight of each label. Opposite intervals are disjoint or the same singleton.
For instance, if the $H$ weight stays strictly below the $N$ weight,
its maximum is below the other's minimum at the last cut in arrow order.

\para{A common lattice on each piece}
Take the connected components of the union of these closed intervals.
Each belongs to one group or is a shared singleton.
Define $G\colon\mathbb Z\to\mathbb Z$ by $G(0)=0$ and
\[
 G(n+1)-G(n)=
 \begin{cases}
 0 &[n,n+1]\text{ lies in an }H\text{ component},\\
 2 &[n,n+1]\text{ lies in an }N\text{ component},\\
 1 &\text{otherwise}.
 \end{cases}
\]
Substitute $t=z^2$ and at each cut take the lattice with basis
$z^{-G(\ell_r)}b_r$. Apply the substitution to all data at this stage,
including groups left unchanged. It preserves every existing residue identity.
The new entry valuations are at least
\[
              2\max(0,x-y)+G(y)-G(x)\ge0 .
\]
The inequality is strict between a component and its exterior, since
one increment across the gap is $1$. Inside an $H$ component the residue
block is the old $H$ block, and inside an $N$ component it is the old $N$
block. On shared singletons the two agree.

Restrict each map to the component containing its weight interval,
setting all other columns to zero. The map remains nonzero. On columns
in that component the old $H$ identity uses no higher exponents outside it
by maximality of the weight, and no lower ones since the old $H$ arrows
cannot decrease exponents. The $N$ argument reverses both inequalities.
On columns outside the component the new cross entries vanish. The same
columns were kept in every row, so left multiplication by $x_j$ respects
the restriction and all identities persist.

\para{Counting cuts}
Merge groups up a balanced binary tree of height $\lceil\log_2 a\rceil$.
At each merge refine the two interval partitions together, obtaining at
most the sum of their piece counts. Each intersection splits into at most
$1+2uv\le1+\lfloor a^2/2\rfloor$ pieces. Starting with one piece
per leaf gives at most $U(a)$ pieces at the root.

No root piece contains an arrow. Otherwise the combined destination map
would be onto $\bigoplus_j\Omega^{p_j}$. For each $j$ choose a vector
with nonzero image under the source map $f_i^j$. Varying $x$ supported
on block $j$ sends this image to any vector in that block and gives zero
in all others. This contradicts $\sum_j p_j>q$.

\para{From scalar to matrix labels}
In the rank descent of \cref{prop:readout} work over $K$ and take a
minimal collection of blocks assigned to one source block of size $q$
with $\sum_j p_j>q$. Its size $a$ is at most $\min(h,q+1)$.
For each selected $j$ take a nonzero column $v_j$ of its reduced target
suffix. Allow $U(a)$ more inputs on the left. At every new cut take the
$\OO$-span of the columns
\[
                  \pi_b(X_w)\rho_j(z_j)
\]
for words $w$ in a fixed basis of $B$ between that cut and the old
suffix. Send such a column to $w_jv_j$, where $w_j$ is the target
product in block $j$. It suffices to check exact relations. A relation
modulo $t$ times this span becomes exact after subtracting $t$ times
an integral combination of the same generators, without changing
the proposed residue.
If this residue reading fails to be well defined, a relation gives a
suffix in $\ker\rho_j$ with a nonzero target column. Prepend units for
the unused inputs to get a strict decrease as before. Choose the suffix combination separately for each label. Padding uses the target unit.

Otherwise the maps are nonzero by inserting units, and concatenation
gives the required arrow identities. As in the closing test we may
thicken each span to a full lattice. Lift the reading on a free basis
and extend linearly over $K$. Add $t^{(i+1)N}\OO^q$ at cut $i$ with
$N$ larger than the pole orders of all lifts and arrows. The added lattice has zero residue reading and each arrow sends it into the corresponding added lattice at the previous cut.
We now have $U(a)+1$ cuts, a contradiction. Hence each such step
reduces the sum of composition lengths. The initial lengths are at most
$\ell$ and $q^2\le d$. Put $M=U(\min\{h,1+\lfloor\sqrt d\rfloor\})$.
Each group of $M$ new inputs allows a step using $U(a)\le M$ of
them, padding the rest by units. Without an embedding we obtain
$\lfloor(k-1)/M\rfloor\le h(\ell-1)$ as in \cref{prop:readout}.
An embedding supplies the fixed exact pair by \cref{thm:semi,thm:rec}.
Finally $\ell\le d$ and $h\le\dim B\le d$
in every successful test.
\end{proof}

\subsection{What the dimension difference controls}
A short test already limits the part of the source that disappears in its
semisimple quotient. For this observation we return to arbitrary fields.

\begin{proposition}[Three inputs bound the radical]\label[proposition]{prop:surplus-radical}
Let $B$ be semisimple over any field. A Laurent restriction at $k\ge3$
with $s=\dim A-\dim B$ forces
\[
 \dim J(A)\le 2s\lceil\log_2(4s+1)\rceil.
\]
\end{proposition}
\begin{proof}
Normalize to $PX_i=\id$ as in \cref{sec:laurent}. For a two-sided ideal
$H\subseteq A$ set $U=X_1^{-1}(H_K)\cap X_3^{-1}(H_K)$. Each preimage
lies in $P(H_K)$ and has dimension at least $\dim H-s$, so
$\dim_K U\ge\dim H-2s$.

Every integral $x\in U$ has residue $u\in B$. Choose $c\in B$ with
$ucu=u$. Indeed a left module projection onto $Bu$ sends $1$ to $cu$
for some $c$ and fixes $u$. Thus $P(X_1(x)X_2(c)X_3(x))$ lies in
$P((H^2)_K)$ with residue $u$. Intersecting a $K$-subspace with the
standard lattice and reducing preserves its dimension by elementary
divisors. Consequently $\dim H-\dim H^2\le 2s$.

Let $a=2s+1$. If $J^{2a-1}\ne0$ for $J=J(A)$, the $a$ strict drops
from $J^a$ to $J^{2a}$ contradict this estimate. Hence $J^{4s+1}=0$.
Sum the estimate for $H=J,J^2,J^4,\ldots$ up to the first zero power.
\end{proof}

We return to $F=\Omega$. A test may involve two very large algebras of
nearly the same dimension. After matching equal matrix factors and removing
them from the test, the remaining ideal has dimension bounded in terms
of $s$ alone.

\begin{theorem}[Semisimple recognition in the dimension difference]\label{thm:surplus}
Let $s$ be a nonnegative integer, $B$ semisimple over $\Omega$ and $\dim A\le\dim B+s$. Put
\[
 \begin{split}
 D&=4s^2+2s\lceil\log_2(4s+1)\rceil,\\
 L&=\max\{2s+2,\,1+D^2U(2s+1)\},\qquad S(s)=1+(s+1)L .
 \end{split}
\]
At $k\ge S(s)$, membership of $T_k(B)$ in the Zariski closure of
restrictions of $T_k(A)$ is equivalent to a multiplicative embedding
of $B$ in $A/J(A)$, allowing a corner. When these conditions hold,
one exact encoder and decoder work at every length.
\end{theorem}
\begin{proof}
An embedding suffices by \cref{thm:semi,thm:rec}. Conversely take a
Laurent test, normalize the unit images to $1$ and retain $S(s)$ inputs.
Write $A/J(A)=\prod_b M_{q_b}$, with projections $\pi_b$, and
$B=\prod_j M_{p_j}$. For lifting zeros we work in an algebraic closure
of $K$ with an extension of the valuation. The residue field is still
$\Omega$.

\para{One free input}
Leave the last input free. On any preceding interval we may insert an
integral linear combination of words, independently on disjoint intervals.
Suppose the resulting source product is singular in a set $H$ of blocks
and left multiplication by the reduced target product loses $c$ dimensions.
Then
\[
                   \sum_{b\in H}q_b\le s+c. \tag{*}
\]
Indeed on each singular block left multiplication loses at least $q_b$
dimensions, one per column. The radical contributes at most its dimension.
The decoded map on the free input therefore has rank at most
$\dim A-\sum_{b\in H}q_b$, and in residue its rank is $\dim B-c$.

\para{One assignment on a whole interval}
Divide the first $(s+1)L$ inputs into $s+1$ intervals of length $L$.
On each interval use the linearized source and target products
\[
       Y\colon (B^{\otimes L})_K\longrightarrow A_K,\qquad
       \mu\colon B^{\otimes L}\longrightarrow B .
\]
For each source block reduce $\det(\pi_bY)$ after scaling the coefficients
to minimum valuation zero. The resulting polynomial $g$ is nonzero and
homogeneous of degree $q_b$. Every zero of $g$ lifts to a zero upstairs.
Indeed restrict the scaled polynomial to a line from that point in a
direction where $g$ is nonzero. The leading coefficient is a unit and
the constant term reduces to zero. All roots are integral and at least
one reduces to zero.

Process intervals from the left. Whenever some as yet unrecorded $b$
has a zero of $g$ above an invertible target product, fix this interval at
a lift and record $b$. By $(*)$ the sum $w$ of the recorded $q_b$ is at
most $s$. Thus on some interval every unrecorded block satisfies, after rescaling $g$ by a constant,
\[
                 g=\prod_j\det(\mu_j)^{m_{bj}},\qquad
                 q_b=\sum_j m_{bj}p_j .
\]
Indeed the zero set lies in the union of these determinant hypersurfaces.
The determinants are irreducible in independent matrix coordinates since
$\mu$ is onto. The Nullstellensatz and unique factorization give the
formula up to scalar. At the unit tensor the right side is nonzero and the
original determinant is one. Thus the original coefficients were integral
and we can take the scalar to be one. Specializing all but one input to
units now gives the \emph{same} factorization for every site of this
interval. This is why we used all linear combinations of words.

\para{Count the exceptions}
A block with just one determinant factor, counted with multiplicity,
has $q_b=p_j$. Match one such block to each $j$ for which one exists.
Every unrecorded block left over either duplicates a match or has at least
two factors. Assign each duplicate to its matched target and each other
leftover block to a smallest factor, with $p_j\le q_b/2$ in the latter case.

Charge $q_b$ for a duplicate and $q_b-p_j$ for any other leftover block.
If the charges exceeded $s-w$, already at most $s+1$ blocks would exceed
it. Select these blocks together with the matches of the selected
duplicates. This takes at most $2s+2$ sites. Form one target idempotent
which deletes the first coordinate in each assigned target block and is
the identity elsewhere. At a distinct site for each selected source block,
lift this same idempotent to make that block singular. This is possible by
the factorization and lifting argument at one site. The target product
is unchanged by repetition. Earlier intervals gave invertible products,
and we use units elsewhere. Thus the loss $c$ in $(*)$ is the sum of the
sizes $p_j$ over distinct assigned indices $j$. Each duplicate's match pays for its target once,
so $(*)$ contradicts the excess. Since every charge is at least $q_b/2$,
the sum of the sizes of all unmatched source blocks, including the
recorded ones, is at most $2s$.

\para{Remove the matches}
Return to the original normalized test over $K$ on this interval alone, padding by units.
Let $I$ be the kernel of projection to the matched source blocks and $B'$
the product of the unmatched target blocks. If $B'=0$ we are done.
At each site reduce the integral vectors in $X_i^{-1}(I_K)$.
For any such $x$ and matched pair $(b,j)$, adding $x$ to $y$ does not
change $\det(\pi_b X_i(y))$. Thus
$\det(y_j+\overline x_j)=\det(y_j)$ for all $y$ in residue.
If $\overline x_j$ had a nonzero row, we could take its negative as
that row of an invertible $y_j$, making the sum singular.
So the reduced space lies in $B'$. Its dimension is at least
$\dim B-\sum_{b\ {\rm matched}}q_b^2=\dim B'$.
Lift a basis of $B'$ at every site and project the decoder to $B'$.
We have obtained $L$ inputs with encoders in $I_K$.

\para{Finish inside the remaining ideal}
By \cref{prop:surplus-radical} we have
$\dim I\le(2s)^2+\dim J(A)\le D$.
The one-input rank test gives $\dim B'\le\dim I$.
Run the rank descent of \cref{prop:readout} for $B'$ with $A$ acting
on the left. All suffix ideals $A_K z_j$ lie in $I_K$.
A simple quotient from a matched block is killed by extending by one
input at the target unit, since the encoders take values in $I_K$. This leaves the chosen target component nonzero.
Otherwise only unmatched blocks occur, each of size at most $2s$.
Unless $B'$ embeds in their product, every $U(2s+1)$ further inputs
therefore give a strict decrease, padding by units as needed.
The same count as before gives
\[
                 L\le [1+(D-1)D]U(2s+1)\le D^2 U(2s+1),
\]
a contradiction. Combining the embedding of $B'$ with the matches
completes the proof.
\end{proof}

The comparison now holds at the same dimension difference, with no
bound on the size of the semisimple target.

\begin{corollary}\label[corollary]{cor:gap}
For every fixed $a,c\in\mathbb N$ and all sufficiently large $s$,
\[
                   a\,S(s)^c<C_4(s).
\]
Here $C_4$ is the Laurent recognition length for $\Omega[x]/(x^4)$.
\end{corollary}
\begin{proof}
The formula gives $\log S(s)=O(\log^2(s+2))$, whereas
$\log C_4(s)$ grows linearly by \cref{thm:jump}.
\end{proof}

The proof of \cref{thm:surplus} also shows that a polynomial bound in $s+1$ for geometric recognition of all
semisimple targets is equivalent to a polynomial bound on
$C_{\rm mark}$. In $L$ one may replace $U(2s+1)$ by the maximum
of $1$ and the marked capacities in widths $2$ through $2s$, since
width one costs one and the remaining widths are at most $2s$. Conversely take
$A=M_q$, $B=\Omega^{q+1}$ and $s=q^2-q-1$ for $q\ge2$.

\para{What remains open}
Cui~\cite[\S11]{CuiIterated} asks whether the matrix bound over
$\mathbb C$ can be made polynomial. Over a fixed algebraically closed field,
is $\beta(q)$ polynomially bounded? Equivalently, does a polynomial in the dimension difference suffice
to recognize all semisimple targets from geometric degeneration over the same field?